\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,enumitem}
\usepackage{microtype}
\usepackage[hyphens]{url}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\K}{\mathbb K}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Hilb}{Hilb}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\Exp}{Exp}
\DeclareMathOperator{\Log}{Log}
\DeclareMathOperator{\Hom}{Hom}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em}
\setlist[itemize]{leftmargin=1.7em}
\allowdisplaybreaks[1]
\title[Another proof of quantum Laurent positivity, II]{Another proof of quantum Laurent positivity, II}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{tangqy24@mails.tsinghua.edu.cn}
\date{November 10, 2026}
\hypersetup{pdftitle={Another proof of quantum Laurent positivity, II},pdfauthor={Qiyue Tang},pdfsubject={A combinatorial proof of quantum Laurent positivity}}
\begin{document}
\begin{abstract}
We give a further combinatorial proof of Laurent positivity for skew-symmetric quantum cluster algebras.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

Fomin and Zelevinsky introduced cluster algebras as an algebraic
framework for total positivity and canonical bases \cite{FZ02}.
Starting from a seed, repeated exchange relations produce a mutation
pattern. Their Laurent phenomenon \cite[Theorem~3.1]{FZ02} states
that every cluster variable is a Laurent polynomial in the variables
of every seed. Immediately after that theorem they conjectured
nonnegativity of its coefficients. The exchange relations are
subtraction-free, but positivity of the simplified Laurent
coefficients requires a separate argument.

Berenstein and Zelevinsky defined quantum cluster algebras by coupling
an exchange matrix with a compatible alternating form \cite{BZ05}.
The variables of a quantum seed commute up to powers of a parameter,
and the associated quantum torus has a distinguished basis of
normalized monomials. Their quantum Laurent phenomenon
\cite[Corollary~5.2]{BZ05} gives
Laurent expansions with coefficients in $\Z[v^{\pm1}]$, where
$v$ is the square root of the usual quantum parameter. Quantum
positivity asserts that these coefficients belong to
$\N[v^{\pm1}]$, where $\N=\{0,1,2,\ldots\}$. Specialization at
$v=1$ gives the corresponding classical statement.

Several early approaches made positivity explicit in particular
classes. Sherman and Zelevinsky constructed positive bases for
rank-two cluster algebras of finite and affine types \cite{SZ04}.
Musiker, Schiffler and Williams obtained expansion formulas for
cluster algebras from surfaces \cite{MSW11}. Lee and Schiffler proved
classical positivity for all skew-symmetric cluster algebras
\cite{LS15}. Gross, Hacking, Keel and Kontsevich developed theta
functions and canonical bases using scattering diagrams
\cite{GHKK18}. In their construction, broken lines record changes
of monomials across walls, and positivity of wall functions controls
the signs in Laurent expansions. Huang extended surface expansion
formulas to quantum cluster algebras, proving positivity for
unpunctured surfaces \cite{Hua22}, and obtained further orbifold
formulas \cite{Hua24}. Burcroff and Lee constructed quantum-weighted
bijections between compatible pairs and broken lines in type $A_2$
and the Kronecker case \cite{BuL26}.

Representation theory supplied graded interpretations of
quantum coefficients. Nakajima related cluster structures to graded
quiver varieties \cite{Nak11}. Qin expressed quantum cluster
variables through Serre polynomials of quiver Grassmannians and
proved positivity for expansions in acyclic seeds \cite{Qin12}.
Kimura and Qin proved quantum positivity throughout mutation classes
containing an acyclic seed \cite{KQ14}. These results identify
coefficients with graded dimensions and make the dependence on the
quantum parameter part of the positivity problem.

Donaldson--Thomas theory provided a method for treating general
mutation sequences. Nagao related cluster transformations to wall
crossing for quiver representations \cite{Nag13}. Efimov expressed
quantum cluster variables using vanishing cycles and reduced their
positivity to purity statements \cite{Efi11}. Davison, Maulik,
Sch\"urmann and Szendr\H oi established the required purity for
quivers admitting a nondegenerate potential homogeneous of positive
degree \cite{DMSS15}. Davison subsequently proved quantum
Laurent positivity for every skew-symmetric quantum cluster algebra
\cite[Theorem~2.4]{Dav18}. His proof uses purity of vanishing-cycle
cohomology and also establishes Lefschetz and parity properties of
the Laurent coefficients.

Davison and Mandel gave a second approach through quantum scattering
diagrams and theta bases \cite{DM21}. Their local positivity theorem
is obtained from Donaldson--Thomas integrality and positivity, and
their scattering construction propagates it to arbitrary rank.
Their quantum theta bases have positive multiplication constants and
contain cluster monomials. Laurent positivity is one consequence.
Positive rank-two quantum dilogarithm factorizations also appear in
Reineke's work \cite{Rei24}, through quiver-moduli intersection
cohomology.

The graph constructions used below have several precedents.
Hausel and Sturmfels described Lawrence toric cohomology by
cographic Stanley--Reisner rings modulo cycle relations
\cite[Theorem~8.3]{HS02}. Reineke, Rhoades and Tewari related
graphical zonotopal algebras, their graded automorphism-group
representations and symmetric-quiver Donaldson--Thomas invariants
\cite{RRT23}. Szenes and Trapeznikova gave acyclic-graph models,
partition recursions and cut-product presentations for type-$A$
toric intersection cohomology \cite{ST23}. Thin quiver
representations and partition formulas also occur in the
abelianization results of Reineke, Stoppa and Weist \cite{RSW12}
and Mozgovoy and Reineke \cite{MR14}. In particular, the latter
derive Harder--Narasimhan products and exponential formulas for
abelian primitive invariants. Meinhardt and Reineke identify
Hodge-theoretic Donaldson--Thomas invariants of zero-potential
quivers with the compactly supported intersection cohomology
of the closure of the stable locus, for
stability conditions whose Euler form is symmetric on dimension
vectors of each fixed slope
\cite[Theorem~1.1]{MR19}.

The fan modules belong to the combinatorial intersection
cohomology theory of Barthel, Brasselet, Fieseler and Kaup
\cite{BBFK00} and Bressler and Lunts \cite{BL00}. They are
constructed recursively from graded polynomial modules on cones.
We state the decomposition, cellular and duality results used
below. For a symmetric graph cone, a flow subdivision and the
cographic quotient give a strict bound on the degrees of its local
minimal-extension module. Graph character identities then identify
that module, including the actions obtained by independently
permuting the two sets of opposite arrows.

Our local coefficient space is the reduced minimal-extension
module of a complete transportation fan. A semistable support
splits into its maximal positive-flow core and an acyclic graph
between balanced components. Summing over invariant partitions
identifies the full plethystic logarithm of the factorization
series with the Frobenius characteristic of this finite graded
representation. The identity holds at every permutation and
includes all block cycles and their return maps. These terms
determine the signed Adams substitutions and the multiple-cover
coefficients. Schur multiplicities then give the positive quantum
factors. This character identity and its factorization application
are the local steps of the proof.

The earlier paper \cite{Tang26} studies the local factorization
through polynomial shuffle quotients, a signed coproduct and
primitive strings. The present argument obtains the local
multiplicities from the graph and fan modules above. The
incoming-coefficient transport and change of roots follow
\cite[Section~4]{OAI26}, as applied to quantum cluster mutation in
\cite{Tang26}. We develop this formal framework below and use the
graph and fan calculation as its positivity input.

\subsection{Main result}

Let $\widetilde B$ be an $m\times n$ integer matrix with
skew-symmetric principal part, and let $\Lambda$ be an integer
alternating matrix satisfying
\[
 \widetilde B^{\,T}\Lambda=(D\ \ 0),
 \qquad D=\operatorname{diag}(d_1,\ldots,d_n),\qquad d_i>0.
\]
We use the normalization $M(a)M(b)=v^{\Lambda(a,b)}M(a+b)$ for
the based monomials in a toric frame. A normalized cluster
monomial in a seed $M'$ is $M'(a)$ with $a_i\ge0$ at mutable
indices; its frozen exponents may be arbitrary integers.

\begin{samepage}
\begin{theorem}[Quantum Laurent positivity]\label{thm:main}
For every compatible quantum seed with skew-symmetric principal
exchange matrix, every seed $M'$ obtained by a finite sequence
of mutations, and every normalized cluster monomial $M'(a)$,
the expansion in the initial toric frame
\[
 M'(a)=\sum_{b\in\Z^m}c_b(v)M(b)
\]
is finite and satisfies $c_b(v)\in\N[v^{\pm1}]$ for every $b$.
The expansion seed may be any seed in the mutation class.
\end{theorem}
\end{samepage}

Rational compatible forms are included after a change of parameter.
Choose $r\in\Z_{>0}$ such that $r\Lambda$ is integral. With
$w=v^{1/r}$ and the integral form $r\Lambda$, the coefficients
belong to $\N[w^{\pm1}]$.

The theorem gives Laurent positivity for arbitrary skew-symmetric
mutation classes, including frozen variables and the general
positive diagonal compatibility matrix in the Berenstein--Zelevinsky
definition. The local factorization is first constructed in a
completion with coefficient field $\Q((t^{-1}))$. A coefficient
recursion propagates nonnegativity, and an exact mutation identity
identifies the transported sections with cluster monomials.
A central coefficient extension compares this integral model with
the given compatible quantum seed. Finally, the quantum Laurent
phenomenon supplies finite Laurent support.

\section{Quantum tori and seeds}\label{sec:seeds}

Lattice vectors are columns.
For an integer $a$, write $[a]_+=\max(a,0)$; this notation applies
coordinatewise to a vector. All frozen variables are invertible.

\subsection{Based monomials}

Let $L$ be a lattice and let $\Lambda:L\times L\to\Z$ be alternating.
The based quantum torus $\mathcal T_\Lambda$ is the free
$\Z[v^{\pm1}]$-module with basis $\{X^a:a\in L\}$ and multiplication
\begin{equation}\label{bz:torus}
 X^aX^b=v^{\Lambda(a,b)}X^{a+b}.
\end{equation}
Bilinearity gives associativity, and $X^{-a}$ is the inverse of $X^a$.
If $e_1,\ldots,e_m$ is a basis and $X_i=X^{e_i}$, then
\begin{equation}\label{bz:ordered}
 X^a=v^{-\sum_{i<j}a_i a_j\Lambda(e_i,e_j)}
       X_1^{a_1}\cdots X_m^{a_m},
 \qquad X_iX_j=v^{2\Lambda(e_i,e_j)}X_jX_i.
\end{equation}
The torus is an Ore domain and embeds in its skew field of fractions
$\mathcal F$ over $\Q(v)$; see \cite[Section~4.1 and Appendix]{BZ05}.
A \emph{toric frame} is a map $M:\Z^m\to\mathcal F$ obtained from
the based monomials by a lattice isomorphism and a skew-field
automorphism. Thus, for an integer alternating form $\Lambda_M$,
\[
 M(a)M(b)=v^{\Lambda_M(a,b)}M(a+b),
\]
and its monomials form a basis of the corresponding Laurent torus.

\subsection{Compatibility and mutation}

Fix $n\le m$. An extended exchange matrix is an integer matrix
$\widetilde B=(b_{ij})\in\operatorname{Mat}_{m\times n}(\Z)$.
Its principal part $B=(b_{ij})_{1\le i,j\le n}$ will always be
skew-symmetric. A \emph{compatible quantum seed}
$(M,\widetilde B)$ satisfies
\begin{equation}\label{bz:compatibility}
 \widetilde B^{\,T}\Lambda_M=(D\ \ 0),
 \qquad D=\operatorname{diag}(d_1,\ldots,d_n),\quad d_i>0.
\end{equation}
The indices $1,\ldots,n$ are mutable; the others are frozen.

Mutation in direction $k\le n$ changes the exchange matrix to
\begin{equation}\label{bz:matrix-mutation}
 b'_{ij}=\begin{cases}
 -b_{ij},& i=k\text{ or }j=k,\\
 b_{ij}+[b_{ik}]_+b_{kj}+b_{ik}[-b_{kj}]_+,&i\ne k,\ j\ne k.
 \end{cases}
\end{equation}
If $\widetilde b_k$ is the $k$th column of $\widetilde B$, the new frame is determined
by
\begin{equation}\label{bz:exchange}
 \begin{split}
 M'(e_i)&=M(e_i)\quad(i\ne k),\\
 M'(e_k)&=M(-e_k+[\widetilde b_k]_+)
             +M(-e_k+[-\widetilde b_k]_+).
 \end{split}
\end{equation}
Define the integral matrix $E$ by
\begin{equation}\label{bz:positive-column}
 Ee_k=-e_k+[\widetilde b_k]_+,
 \qquad Ee_i=e_i\quad(i\ne k).
\end{equation}
Then $\Lambda_{M'}=E^T\Lambda_M E$. The entries with one index $k$
are the same whether $[\widetilde b_k]_+$ or
$[-\widetilde b_k]_+$ is used, since
$\Lambda_M(\widetilde b_k,e_i)=d_k\delta_{ki}$.
This also shows that the two summands in \eqref{bz:exchange}
have the same commutation factor with $M(e_i)$ for $i\ne k$.
To check independence, let $\mathcal D_0$ be the division subfield
generated by $\Q(v)$ and the $M(e_i)$ with $i\ne k$.
Writing $X_k=M(e_k)$, the exchange expression has the form
$M'(e_k)=X_k^{-1}R$ with $0\ne R\in\mathcal D_0$.
For every $r\in\Z$, the power $M'(e_k)^r$ is $X_k^{-r}$ times a
nonzero element of $\mathcal D_0$. Distinct powers are therefore linearly
independent over $\mathcal D_0$, and
$X_k=R\,M'(e_k)^{-1}$ shows that the fraction field is unchanged.
The new generators thus define a toric frame, whose arbitrary based
monomials are obtained by \eqref{bz:ordered} with $M'$ in place of
$X$. These definitions are the conventions of
\cite[Sections~3--4]{BZ05}.

The quantum cluster algebra is generated by all mutable variables
obtained by finite sequences of these mutations, together with the
invertible frozen variables, over $\Z[v^{\pm1}]$.
A \emph{normalized cluster monomial} is $M'(a)$ in some seed, where
$a_i\ge0$ for $i\le n$ and $a_i\in\Z$ for $i>n$.

\begin{theorem}[Quantum Laurent phenomenon, \cite{BZ05}]\label{bz:laurent}
Every normalized cluster monomial has a finite expansion in the based
monomials of every seed, with coefficients in $\Z[v^{\pm1}]$.
\end{theorem}

\begin{lemma}\label{bz:component-constants}
The compatibility constants $d_i$ are constant on each connected
component of the graph with vertices $1,\ldots,n$ and edges
$\{i,j\}$ for $b_{ij}\ne0$.
\end{lemma}
\begin{proof}
Multiplication of \eqref{bz:compatibility} by $\widetilde B$ gives
$\widetilde B^T\Lambda_M\widetilde B=DB$. The left side is
alternating. Since $B^T=-B$, this implies $DB=BD$, or
$(d_i-d_j)b_{ij}=0$ for every $i,j$. Equality propagates along each
edge path.
\end{proof}

\begin{example}\label{bz:one-mutation}
Take $B=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$
and $\Lambda_M=B$, so $B^T\Lambda_M=I_2$.
Mutation at $1$ gives
\[
 M'(e_1)=M(-e_1)+M(-e_1+e_2).
\]
The coefficient of each based monomial is $1$. In ordinary ordered
variables the second summand is $vX_1^{-1}X_2$, by
\eqref{bz:ordered}.
\end{example}

\section{Polynomial modules on fans}\label{fan:section}

All vector spaces and polynomial rings in this section are over $\Q$.
The polynomial-module constructions below are defined over $\Q$;
their stated exactness, freeness and duality properties may equivalently
be checked after the faithful scalar extension $\Q\subset\R$.
A cone in a finite-dimensional vector space $W$ means a strongly convex
rational polyhedral cone in $W_{\R}$. A fan $\Delta$ is a finite collection
of cones, closed under taking faces, such that the intersection of two
cones is a face of each. We write $\tau\preceq\sigma$ for the face relation,
$W_\sigma=\operatorname{span}_{\Q}(\sigma\cap W)$, and $\partial\sigma$ for the
fan of proper faces of $\sigma$. The fan is complete if its support is
$W_{\R}$. When its support is a full-dimensional convex cone, its boundary
fan consists of the cones contained in the topological boundary of the
support. The boundary of a complete fan is empty.
A fan is pure of dimension $d$ if every maximal cone has dimension $d$.

\subsection{Stalks, sections, and minimal extensions}

Put
\[
 A_W=\Sym(W^*),\qquad A_\sigma=\Sym(W_\sigma^*).
\]
A linear form has degree one throughout the fan calculation. Thus the
variable $q$ records half the usual cohomological degree. Restriction of
linear forms defines a surjection $A_\sigma\to A_\tau$ whenever
$\tau\preceq\sigma$.

A sheaf of graded polynomial modules on $\Delta$ is a collection of
finitely generated graded $A_\sigma$-modules $\mathcal F_\sigma$, together
with compatible degree-preserving restriction maps
$\mathcal F_\sigma\to\mathcal F_\tau$. For a subfan $\Gamma$, its sections
are the compatible tuples
\[
 \mathcal F(\Gamma)=
 \left\{(f_\sigma)\in\prod_{\sigma\in\Gamma}\mathcal F_\sigma:
       f_\sigma|_\tau=f_\tau\text{ if }\tau\preceq\sigma\right\}.
\]
For $\Gamma'\subseteq\Gamma$, set
$\mathcal F(\Gamma,\Gamma')=
\ker(\mathcal F(\Gamma)\to\mathcal F(\Gamma'))$.
On the fan of faces of one cone, $\mathcal F(\sigma)$ is its stalk
$\mathcal F_\sigma$.

The sheaf is \emph{pure} if every stalk is a finite free graded
$A_\sigma$-module and every restriction
$\mathcal F_\sigma\to\mathcal F(\partial\sigma)$ is surjective.
The latter condition implies surjectivity of restriction to every
subfan: extend a section one cone at a time, in increasing dimension.
For a graded $A_\sigma$-module $M$, write
\begin{equation}\label{fan:reduction}
 \overline M=M/A_\sigma^{>0}M.
\end{equation}
If $M$ is a module of sections on a full-dimensional fan in $W$, the
reduction is taken by $A_W^{>0}$.

\begin{definition}\label{fan:minimal-definition}
A normalized minimal-extension sheaf $\mathcal L$ on $\Delta$ is a pure
sheaf such that $\mathcal L_0=\Q$ in degree zero and, for every nonzero
cone $\sigma$, restriction induces an isomorphism
\begin{equation}\label{fan:minimal}
 \overline{\mathcal L_\sigma}
 \xrightarrow{\ \sim\ }
 \mathcal L(\partial\sigma)\big/
 A_\sigma^{>0}\mathcal L(\partial\sigma).
\end{equation}
\end{definition}

This definition gives an explicit recursive construction. Having defined
$\mathcal L$ on the proper faces of $\sigma$, choose homogeneous lifts
of a basis of the quotient on the right of \eqref{fan:minimal}. Take the
free $A_\sigma$-module on these lifts and map it onto the boundary
module. Graded Nakayama's lemma gives surjectivity, and the resulting
map is a minimal free cover. Induction constructs $\mathcal L$ on the
whole fan. Lifting maps between these free covers shows that two such
sheaves are isomorphic by an isomorphism that is the identity at the
zero cone.

For a simplicial cone the polynomial sheaf $\mathcal A$, with
$\mathcal A_\sigma=A_\sigma$, is minimal. Choose its ray coordinates.
Inclusion--exclusion over the coordinate facets extends every compatible
boundary tuple to a polynomial. A polynomial vanishing on every facet
is divisible by the product of those coordinates, so the restriction
kernel lies in the positive-degree ideal. It follows
by induction that $\mathcal A$ is a minimal extension on a simplicial
fan. Its sections are the piecewise polynomial functions on the fan.

\subsection{The algebraic fan theorems used below}

We use the following facts from the polynomial-module theory of fans.
They are the decomposition, cellular, and duality theorems of
\cite[Theorems 2.3--2.4, Corollary 2.5, Theorems 3.8--3.9, 3.14 and 4.3,
Corollary 3.15, and Theorem 5.3]{BBFK00}; see also
\cite[Theorems 4.7 and 5.5 and Proposition 7.8]{BL00}.

\begin{theorem}[Algebraic fan theorems]\label{fan:basic}
Let $\Delta$ be a pure $d$-dimensional fan in $W$, where $\dim W=d$.
Assume that $\Delta$ is complete or has full-dimensional convex
support, and let $\mathcal L$ be a normalized minimal-extension sheaf.
\begin{enumerate}
\item The modules
$\mathcal L(\Delta)$ and $\mathcal L(\Delta,\partial\Delta)$ are finite
free graded $A_W$-modules.
\item If $\pi:\widetilde\Delta\to\Delta$ is a subdivision and
$\widetilde{\mathcal L}$ is pure, its direct image
$(\pi_*\widetilde{\mathcal L})_\sigma=
\widetilde{\mathcal L}(\pi^{-1}\sigma)$ is pure. In particular, the
direct image of the polynomial sheaf of a simplicial subdivision has
$\mathcal L$ as a graded direct summand.
\item The augmented cellular complexes of $\mathcal L$ are exact.
The complex with terms over all cones resolves
$\mathcal L(\Delta,\partial\Delta)$; the complex with terms over
cones not in $\partial\Delta$ resolves $\mathcal L(\Delta)$.
A cone $\tau$ of codimension $c$ contributes its stalk tensored with
the orientation line of $W/W_\tau$, in cellular degree $c$.
\item There is an intersection product and an evaluation map giving
a perfect graded $A_W$-bilinear pairing
\begin{equation}\label{fan:ordinary-pairing}
 \mathcal L(\Delta)\otimes_{A_W}
 \mathcal L(\Delta,\partial\Delta)
 \longrightarrow A_W[-d].
\end{equation}
Here the generator of $A_W[-d]$ has degree $d$.
The product is constructed recursively by free-module lifts and
complements; every choice permitted in that construction gives a
perfect pairing.
\end{enumerate}
\end{theorem}

The freeness in part (i) is often called quasiconvexity. We will apply
the theorem only to the complete and convex-support cases explicitly
listed. In part (iii), choices of orientations give the usual signed
restriction maps; the orientation lines retain their natural
transformation under a linear automorphism of the fan.

We record the direct-summand construction because reduction of that
summand will supply the local degree bound. Suppose $\mathcal F$ is
pure and $\mathcal F_0=\Q$. Inductively construct maps
$\alpha:\mathcal L\to\mathcal F$ and
$\beta:\mathcal F\to\mathcal L$ with $\beta\alpha=1$.
At a cone $\sigma$, freeness of the source and surjectivity onto the
boundary permit both maps to be lifted from the proper faces.
On reduction, the composite $\beta_\sigma\alpha_\sigma$ is the identity:
its boundary restriction is the identity, and
\eqref{fan:minimal} identifies the reduced stalk with the reduced
boundary. A degree-zero endomorphism of a finite free graded module
that is invertible on reduction is invertible. To see this directly,
order a homogeneous basis by degree. Its matrix is block triangular,
and its diagonal blocks are the constant invertible reduced blocks.
Replacing $\beta_\sigma$ by
$(\beta_\sigma\alpha_\sigma)^{-1}\beta_\sigma$ preserves its boundary
restriction and makes the composite the identity. This constructs a
splitting on the whole fan. Consequently,
\begin{equation}\label{fan:reduced-summand}
 \overline{\mathcal L_\sigma}
 \text{ is a graded direct summand of }
 \overline{\mathcal F_\sigma}.
\end{equation}

\begin{lemma}[Smooth factors]\label{fan:smooth}
If $\sigma$ is a cone and $\eta=\R_{\geq0}^{u}$ is a simplicial
orthant, then
\[
 \overline{\mathcal L}_{\sigma\times\eta}
 \cong\overline{\mathcal L}_\sigma.
\]
For a chosen compatible action on $\mathcal L_\sigma$, the product
construction carries the induced action of automorphisms of $\sigma$
and permutations of the orthant coordinates. The latter act trivially
on the reduced factor.
\end{lemma}

\begin{proof}
It suffices to adjoin one coordinate $z$. On a product face put
$\mathcal F_{\tau\times\R_{\geq0}}=\mathcal L_\tau[z]$ and
$\mathcal F_{\tau\times\{0\}}=\mathcal L_\tau$.
A boundary section of $\tau\times\R_{\geq0}$ is a pair
\[
 (a(z),b)\in\mathcal L(\partial\tau)[z]\times\mathcal L_\tau,
 \qquad a(0)=b|_{\partial\tau}.
\]
Write $a(z)-b|_{\partial\tau}=z c(z)$ and lift each coefficient of
$c$ to $\mathcal L_\tau$. Then $b+z\widetilde c(z)$ lifts the pair.
The kernel of this boundary restriction is
$z\mathcal L(\tau,\partial\tau)[z]$. It lies in the positive-degree
ideal times $\mathcal L_\tau[z]$, so the free cover is minimal.
Thus $\mathcal F$ is a normalized minimal extension. Reduction removes
$z$. Iteration proves the assertion, including the stated actions.
\end{proof}

\section{Graph cones and local degree bounds}\label{graph:section}

Let $G$ be a connected loopless multigraph with vertex set $V$, edge
set $E$, $s=|V|$, and $R=|E|$. Replace each edge by two opposite arrows
and denote the arrow set by $\vec E$. The incidence map and its
transpose are
\[
 \partial:\Q^{\vec E}\longrightarrow\Q^V_0,
 \qquad\partial(e_{i\to j})=e_i-e_j,
 \qquad
 \partial^T:\Q^V/\Q\mathbf1\longrightarrow\Q^{\vec E},
\]
where $\Q^V_0$ is the subspace with coordinate sum zero. Set
\begin{equation}\label{graph:cone}
 N_G=\Q^{\vec E}/\im\partial^T,
 \qquad
 \sigma_G=\operatorname{image}(\R_{\geq0}^{\vec E}\to(N_G)_\R).
\end{equation}
The dual cone is the nonnegative circulation cone
\begin{equation}\label{graph:circulations}
 C_G=\{x\in\R_{\geq0}^{\vec E}:\partial x=0\},
 \qquad d_G=\dim\sigma_G=2R-s+1.
\end{equation}
The quotient map shows that $\sigma_G$ spans $N_G$. A potential whose
differences are nonnegative on both directions of every edge is
constant, so $\im\partial^T\cap\R_{\geq0}^{\vec E}=\{0\}$.
Equivalently, the circulation that is one on every arrow is strictly
positive and defines a strictly positive functional on $\sigma_G$.
Thus $\sigma_G$ is strongly convex.

\subsection{The flow subdivision and its reduced ring}

Choose $\theta\in\Q^V_0$ such that
$\theta(S):=\sum_{i\in S}\theta_i\ne0$ for every nonempty proper
$S\subset V$. Consider
\begin{equation}\label{graph:flow-polyhedron}
 P_\theta=\{x\in\R_{\geq0}^{\vec E}:\partial x=\theta\}.
\end{equation}
This polyhedron is nonempty: along paths in the connected bidirected
graph, route the positive supplies to the negative supplies. Adding
a sufficiently large strictly positive circulation produces a point
with all coordinates positive. Its affine dimension is therefore
$d_G$.

\begin{lemma}\label{graph:flow-subdivision}
Every vertex of $P_\theta$ has a spanning-tree support. Its minimizing
normal fan $\Sigma_\theta$ is a simplicial subdivision of $\sigma_G$.
Its ring of piecewise polynomials, reduced by global linear forms,
is
\begin{equation}\label{graph:cut-algebra}
 A_G=
 \frac{\Sym(\Q^V/\Q\mathbf1)}{
  \left(\displaystyle\prod_{e\in\delta(S)}
       (x_{h(e)}-x_{t(e)}):\varnothing\ne S\ne V\right)}.
\end{equation}
Here $x_i$ denotes the image of the $i$th coordinate vector, an
orientation of each edge is chosen, $t(e)$ and $h(e)$ are its tail
and head, and $\delta(S)$
is the undirected cut between $S$ and its complement.
\end{lemma}

\begin{proof}
If a positive support contains an undirected circuit, including a
pair of opposite arrows, a signed circuit flow gives a nonzero vector
in $\ker\partial$ supported there. Small
positive and negative multiples preserve nonnegativity, so the point
is not a vertex. A disconnected feasible support has a component $S$
with $\theta(S)=0$, which the choice of $\theta$ excludes. A vertex
support is consequently a spanning tree, with $s-1$ positive
coordinates. The other $2R-s+1$ coordinate constraints are independent
on the affine flow space, because a prescribed flow on the complement
of a spanning tree extends uniquely to a circulation. Hence every
vertex is simple.

A cost in $N_G$ has a finite minimum on $P_\theta$ exactly when it is
nonnegative on its recession cone $C_G$. The minimizing normal fan
therefore has support $\sigma_G$. Simplicity makes that fan
simplicial.

For $I\subseteq\vec E$, the coordinate faces $x_a=0$, $a\in I$,
meet precisely when the arrows $J=\vec E\setminus I$ support a
$\theta$-flow. The flow-feasibility criterion is
\begin{equation}\label{graph:feasibility}
 \theta(S)\leq0\quad
 \text{whenever no arrow of $J$ leaves $S$}.
\end{equation}
Necessity follows by summing the incidence equations over $S$.
For sufficiency, Farkas' lemma would otherwise give a vertex potential
$y$ nondecreasing along every arrow of $J$ and with
$\sum_i y_i\theta_i>0$. Subtract its minimum and write $y$ as a
nonnegative linear combination of characteristic functions of its
upper level sets. Each upper level set has no outgoing arrow of $J$,
contradicting \eqref{graph:feasibility}.

Write $\delta^+(S)=\{i\to j:i\in S,\ j\notin S\}$.
The Stanley--Reisner ideal of $\Sigma_\theta$ is
\begin{equation}\label{graph:flow-SR}
 I_\theta=
 \left(\prod_{a\in\delta^+(S)}z_a:\theta(S)>0\right).
\end{equation}
A coordinate face that is empty is represented by a ghost variable
and the corresponding linear monomial belongs to $I_\theta$.
Every nonempty coordinate face contains a vertex. The active coordinate
constraints there are independent, so this face is a facet and
distinct non-ghost arrows give distinct rays of the normal fan.
For each non-ghost arrow $a$, let $z_a$ be the piecewise linear
function taking value one on the ray generator given by the class
of $e_a$ and zero on the other ray generators. On each simplicial
cone these functions are linear coordinates. Compatibility on
common faces gives a basis of monomials whose ray sets lie in a
cone; all other monomials vanish. Thus the piecewise polynomial ring is
$\Q[z_a:a\in\vec E]/I_\theta$.
The global linear forms are $N_G^*=\ker\partial$; a vector
$\ell=(\ell_a)$ maps to $\sum_a\ell_a z_a$.
Dividing by them identifies $z_{i\to j}$ with $x_i-x_j$.
In particular, the variables for opposite arrows become negatives.
Of $S$ and $V\setminus S$, exactly one has positive $\theta$-sum.
Their outgoing-cut products become the same cut product up to sign.
Thus \eqref{graph:flow-SR} becomes the ideal in
\eqref{graph:cut-algebra}.
\end{proof}

This cut-product presentation appears in
\cite[Theorem 8.3]{HS02} and \cite[Theorem 6.3]{ST23}.
The graph action will be defined directly on the quotient;
the subdivision $\Sigma_\theta$ is used for the degree bound.

\subsection{The cographic quotient}

Orient one copy of each undirected edge and put
\[
 K_G=\ker(\partial:\Q^E\to\Q^V_0),\qquad r_G=R-s+1.
\]
The cographic independence complex consists of the sets $J\subseteq E$
for which $G\setminus J$ is connected. Its Stanley--Reisner ring is
\begin{equation}\label{graph:cographic-ring}
 S_G=\Q[z_e:e\in E]/(z_J:G\setminus J\text{ is disconnected}),
 \qquad z_J=\prod_{e\in J}z_e.
\end{equation}
Its maximal faces are the complements of spanning trees, and their
cardinality is $r_G$.

\begin{lemma}\label{graph:cographic-degree}
A basis of $K_G$, viewed as linear forms in $S_G$, is a linear system
of parameters and a regular sequence, and
\begin{equation}\label{graph:cycle-quotient}
 S_G/(K_G)\cong A_G.
\end{equation}
Consequently $A_G$ is finite-dimensional and
\begin{equation}\label{graph:degree-bound}
 \deg_q\Hilb(A_G;q)\leq R-s+1.
\end{equation}
Every automorphism of $G$ acts naturally on $A_G$ as a graded
representation. Parallel-edge permutations fixing the vertices act
trivially.
\end{lemma}

\begin{proof}
For any spanning tree $T$, projection gives an isomorphism
$K_G\to\Q^{E\setminus T}$. Indeed, arbitrary values on the non-tree
edges have a uniquely determined correction on the tree that makes
the divergence zero. Thus the restrictions of a basis of $K_G$ to
every maximal face of the complex are a basis of all its linear
coordinates.

Order the edges, and order the maximal faces $B_1,\ldots,B_N$
lexicographically. For $i<j$, let $e$ be the least edge in
$B_i\mathbin{\triangle}B_j$; then $e\in B_i\setminus B_j$.
Write $T_i=E\setminus B_i$ and $T_j=E\setminus B_j$.
Deleting $e$ from $T_j$ gives a cut crossed by an edge
$f\in T_i\setminus T_j=B_j\setminus B_i$.
Thus $B'=B_j\setminus\{f\}\cup\{e\}$ is a maximal face.
Since $e<f$, it precedes $B_j$, and
\[
 B_i\cap B_j\subseteq B'\cap B_j=B_j\setminus\{f\}.
\]
Hence the intersection of the simplex on $B_j$ with the preceding
simplices is a union of its facets.

Let $\Delta_i$ be the complex on $B_1,\ldots,B_i$, and put
\[
 R_i=\{e\in B_i:B_i\setminus\{e\}\in\Delta_{i-1}\}
 \quad(i>1),\qquad R_1=\varnothing.
\]
The faces introduced at step $i$ are exactly the sets $J$ with
$R_i\subseteq J\subseteq B_i$. Consequently, for $i>1$ the
restriction of Stanley--Reisner rings has kernel
\[
 \ker\bigl(\Q[\Delta_i]\longrightarrow\Q[\Delta_{i-1}]\bigr)
   =z_{R_i}\Q[z_e:e\in B_i].
\]
Let $A=\Sym(K_G)$ act by the linear forms above. Its restriction
to each $\Q[z_e:e\in B_i]$ is an isomorphism. The first ring
$\Q[\Delta_1]$ is therefore free over $A$, as is every displayed
kernel. Inductively the restriction sequence splits over $A$, so
$S_G$ is finite free over $A$. The parameters are thus a regular
sequence. Summing monomials by their positive supports gives
$\Hilb(S_G;q)=\sum_J(q/(1-q))^{|J|}$, and reduction by the
$r_G$ parameters gives
\begin{equation}\label{graph:face-hilbert}
 \Hilb(A_G;q)=
 \sum_{J:\,G\setminus J\,\mathrm{connected}}
 q^{|J|}(1-q)^{r_G-|J|},
\end{equation}
and the degree of this polynomial is at most $r_G$.

The quotient of the linear span of the variables by $K_G$ is the
incidence image $\Q^V_0$, identified with $\Q^V/\Q\mathbf1$.
Under this identification $z_{i\to j}$ maps to $x_i-x_j$.
The monomial ideal in \eqref{graph:cographic-ring} is generated by
products over cuts: deleting $J$ disconnects $G$ if and only if $J$
contains a nonempty cut. This proves \eqref{graph:cycle-quotient}.

An automorphism acts on the oriented edge space by signed
permutation, and preserves both the monomial ideal and $K_G$.
It therefore acts on the quotient. In
\eqref{graph:cut-algebra} this action is the induced permutation of
the vertex differences. This proves the last assertion.
\end{proof}

\subsection{Faces and contractions}

An arrow support $K\subseteq\vec E$ is \emph{totally cyclic} if each
of its arrows belongs to a directed cycle. Equivalently, it is the
positive support of a nonnegative circulation. The empty support is
allowed. Write $\pi(K)$ for its strongly connected components,
including isolated vertices.

\begin{lemma}\label{graph:contraction}
The faces of $\sigma_G$ are indexed by totally cyclic supports $K$.
The face corresponding to $K$ is generated by the coordinate classes
outside $K$ and has a canonical product decomposition
\begin{equation}\label{graph:contraction-product}
 \tau_K\cong\sigma_{G/\pi(K)}\times\R_{\geq0}^{u_K},
 \qquad u_K=2|E_{\mathrm{int}}|-|K|.
\end{equation}
Here $E_{\mathrm{int}}$ consists of the undirected edges internal to
the blocks of $\pi(K)$; loops are deleted from the contracted graph.
Moreover,
\begin{equation}\label{graph:tangent}
 M_K=\ker(\partial:\Q^K\to\Q^V),\qquad
 \dim M_K=|K|-s+|\pi(K)|,
\end{equation}
is dual to $N_G/(N_G)_{\tau_K}$.
All these descriptions are equivariant under automorphisms of the
directed configuration preserving $K$.
\end{lemma}

\begin{proof}
Every face of the nonnegative circulation cone is specified by its
positive support. A positive circulation is a sum of directed-cycle
flows, so those supports are exactly the totally cyclic ones.
Duality of faces then identifies the corresponding face of
$\sigma_G$ with the cone generated by coordinates outside $K$.
The linear relations between these coordinates form
\[
 \im\partial^T\cap\Q^{\vec E\setminus K}.
\]
The image of a potential under $\partial^T$ lies in this intersection
precisely when its differences vanish on every arrow of $K$, or
equivalently when the potential is constant on each block of $\pi(K)$.
Such a potential has zero
difference on every unused internal arrow. On the cross arrows its
differences are exactly the incidence relations of the contracted
graph. The internal unused coordinates are consequently independent
orthant coordinates, proving \eqref{graph:contraction-product}.

The tangent space to the dual face is the circulation space supported
on $K$, namely $M_K$. Incidence has rank $s-|\pi(K)|$ on that support,
which gives \eqref{graph:tangent}. The description uses only coordinate
subspaces, incidence, and the intrinsic component partition; hence
it is equivariant. In the contracted directed graph, an automorphism
may permute the two opposite parallel-arrow sets independently.
\end{proof}

\begin{proposition}[Strict local degree bound]\label{graph:strict-bound}
For $s>1$,
\begin{equation}\label{graph:strict-degree}
 \deg_q\overline{\mathcal L}_{\sigma_G}
 \leq R-s+1<\frac{\dim\sigma_G}{2}.
\end{equation}
For every nonzero cone $\tau$ that is a face of $\sigma_G$ or a
product of such a face with a smooth orthant,
$\deg_q\overline{\mathcal L}_\tau<\dim(\tau)/2$.
\end{proposition}

\begin{proof}
Push the polynomial sheaf of $\Sigma_\theta$ forward to the face fan
of $\sigma_G$. Its stalk at $\sigma_G$ is the ring of piecewise
polynomials on $\Sigma_\theta$. By Theorem~\ref{fan:basic}(ii) and
\eqref{fan:reduced-summand}, its reduction contains
$\overline{\mathcal L}_{\sigma_G}$ as a graded direct summand.
Lemma~\ref{graph:flow-subdivision} identifies that reduction with
$A_G$. Lemma~\ref{graph:cographic-degree} therefore bounds its degree
by $R-s+1$. The strict inequality follows from
\[
 2(R-s+1)<2R-s+1\qquad(s>1).
\]
Apply Lemma~\ref{graph:contraction} to each face, and use
Lemma~\ref{fan:smooth} to remove its orthant factor. A contracted
graph with one vertex has zero cone and reduced module $\Q$.
A positive-dimensional smooth orthant has the same degree-zero
reduction, which also satisfies the strict bound.
\end{proof}

\section{Equivariant graph characters}\label{graph:character-section}

\subsection{Canonical actions and the cellular formula}

Let a finite group act linearly on a fan. It acts on every polynomial
stalk by pullback. A compatible action on a sheaf is semilinear with
respect to these stalk actions. Such actions on minimal extensions
can be constructed recursively: choose a cone in each orbit, make
the minimal free cover equivariant under its stabilizer, and transport
it around the orbit. The equivariant cover is obtained by averaging
the homogeneous lifting maps.

We will use the strict degree condition
\begin{equation}\label{fan:V}
 \deg_q\overline{\mathcal L}_\tau<\frac{\dim\tau}{2}
 \qquad(\tau\ne0).
\end{equation}
Proposition~\ref{graph:strict-bound} establishes it for the graph
cones and their smooth products. Under \eqref{fan:V}, the normalized
minimal extension and its action are canonical. Here is the relevant
rigidity argument. Suppose two morphisms agree on the proper faces
of a cone $\tau$. Their difference maps $\mathcal L_\tau$ into
$\mathcal L(\tau,\partial\tau)$. The source has free generators
in degrees less than $\dim\tau/2$. By
\eqref{fan:ordinary-pairing}, the target has free generators in the
complementary degrees, all greater than $\dim\tau/2$.
A degree-zero map between them is zero. Starting at the zero cone
proves uniqueness of a normalized morphism. Existence follows from
the free-cover construction. In particular, the normalized
isomorphisms attached to group elements obey the group law. This is
the rigidity criterion of \cite[Remark 1.8(ii),(iii)]{BBFK00} with
the degree convention fixed above.

For a finite graded representation $V=\bigoplus_jV_j$ define
\[
 \Tr(g\mid V;q)=\sum_j\Tr(g\mid V_j)q^j.
\]
For a cone fixed by $g$, put
$L_\tau(g;q)=\Tr(g\mid\overline{\mathcal L}_\tau;q)$.
On a complete or convex-support fan in $W$ write
\[
 R_\Delta(g;q)=\Tr(g\mid\overline{\mathcal L(\Delta)};q),
 \qquad
 R^!_\Delta(g;q)=
 \Tr(g\mid\overline{\mathcal L(\Delta,\partial\Delta)};q).
\]

\begin{proposition}[Equivariant cellular formula]\label{fan:cellular}
Let $\Delta$ be a complete or convex-support fan of dimension
$d=\dim W$. Let $g$ belong to a finite group of fan automorphisms,
with a compatible action on $\mathcal L$. Then
\begin{equation}\label{fan:cellular-equation}
 R^!_\Delta(g;q)=
 \sum_{\substack{\tau\in\Delta\\g\tau=\tau}}
 \det(q-g\mid W/W_\tau)L_\tau(g;q).
\end{equation}
For $R_\Delta$ the corresponding sum is over the cones outside the
boundary fan. In particular the two sums coincide for a complete fan.
\end{proposition}

\begin{proof}
Take the equivariant cellular complex in Theorem~\ref{fan:basic}(iii)
and reduce it by the global parameters using the Koszul complex.
Because the resolved module is free over $A_W$, its higher Koszul
homology is zero. For a fixed cone $\tau$, an equivariant homogeneous
lift of its reduced stalk gives
$\mathcal L_\tau\cong A_\tau\otimes\overline{\mathcal L}_\tau$.
Put $U=W/W_\tau$ and $c=\dim U$. The missing global parameters form
$U^*$, so the Koszul Euler character of this term is
$\det(1-qg^{-1}\mid U)L_\tau(g;q)$.
Its cellular degree supplies $(-1)^c$, and its orientation line
supplies $\det(g\mid U)$. Since $g$ has finite order, that determinant
is the orientation sign. The identity
\begin{equation}\label{fan:orientation-identity}
 (-1)^c\det(g\mid U)\det(1-qg^{-1}\mid U)
 =\det(q-g\mid U)
\end{equation}
proves the contribution in \eqref{fan:cellular-equation}.
Summands in a nontrivial orbit of cones have zero trace. The absolute
cellular resolution omits the boundary cones, giving the second
assertion.
\end{proof}

\begin{proposition}[Equivariant duality]\label{fan:duality}
Let $\Delta$ be complete or have full-dimensional convex support
in $W$, and put $d=\dim W$. Let a finite group act on $\Delta$.
Assume \eqref{fan:V} for every nonzero cone and use the normalized
action on $\mathcal L$. For every group element $g$,
\begin{equation}\label{fan:duality-equation}
 R^!_\Delta(g;q)=q^dR_\Delta(g^{-1};q^{-1}).
\end{equation}
In particular, for a complete fan $R_\Delta$ is the character of an
actual finite graded representation concentrated in degrees
$0,\ldots,d$ and satisfies this reciprocal identity.
\end{proposition}

\begin{proof}
In \eqref{fan:cellular-equation}, the zero cone contributes
$\det(q-g\mid W)$, with leading coefficient one in degree $d$.
Every nonzero cone contributes in degrees at most
\[
 d-\dim\tau+\deg L_\tau
 <d-\tfrac12\dim\tau<d.
\]
Thus the top reduced relative degree is $d$, its dimension is one,
and every $g$ acts there as the identity. There are no higher reduced
degrees. Consequently the degree-zero evaluation in
\eqref{fan:ordinary-pairing} is unique up to a scalar and is
equivariant: it is determined by the image of this single top
generator.

Start the intersection product with ordinary multiplication on
$\mathcal L_0=\Q$. At a nonzero cone $\tau$, average a relative
interior vector over the cone stabilizer. Its span is a fixed line.
Let $B\subset A_\tau$ be the polynomial subring on linear forms that
vanish on this line. Projection along the line identifies
$\partial\tau$ with a complete fan, so its section module is free
over $B$. Form
\[
 F_\tau=A_\tau\otimes_B\mathcal L(\partial\tau),
 \qquad
 \beta:F_\tau\longrightarrow\mathcal L(\partial\tau).
\]
Lift the restriction $r:\mathcal L_\tau\to
\mathcal L(\partial\tau)$ to a map
$\alpha:\mathcal L_\tau\to F_\tau$ and average that lift. It still
satisfies $\beta\alpha=r$. On reduction $\overline r$ is an
isomorphism, so $\overline\alpha$ is injective and $\alpha$ is a
split embedding of graded free modules.

Choose a stabilizer-invariant complement to
$\im\overline\alpha$ in $\overline F_\tau$, lying in
$\ker\overline\beta$, and choose an equivariant homogeneous
lift of this generating representation.
For a lifted generator $f$, its image $\beta(f)$ belongs to
$A_\tau^{>0}\mathcal L(\partial\tau)$.
Surjectivity of $r$ gives a lift
$x\in A_\tau^{>0}\mathcal L_\tau$ with $r(x)=\beta(f)$.
Choose these lifts as a homogeneous linear map on the chosen
complement and average that map over the stabilizer. The equality
$r(x)=\beta(f)$ is preserved, so the correction is equivariant.
Replace $f$ by $f-\alpha(x)$. The new lift lies in $\ker\beta$ and
has the same reduction. These lifts form an equivariant free
complement $K$ with
$F_\tau=\alpha(\mathcal L_\tau)\oplus K$ and $K\subseteq\ker\beta$.
Extend the already constructed boundary product to $F_\tau$ and
project it along $K$ to $\mathcal L_\tau$. Repeating by cone orbits
gives an equivariant product. These are the lift and complement
choices in \cite[Section 5.1]{BBFK00}; the perfect-pairing assertion
of Theorem~\ref{fan:basic}(iv) applies to them.

The resulting pairing, followed by the equivariant evaluation, is
an invariant perfect pairing. Reducing it by global parameters
identifies relative degree $j$ with the dual of absolute degree
$d-j$. This gives \eqref{fan:duality-equation}. All stalk generators
and polynomial rings have nonnegative degrees, so a complete fan
has no negative reduced degree. The preceding top-degree calculation
excludes degrees above $d$.
\end{proof}

For a finite group acting on a rational representation, the character
at $g^{-1}$ equals that at $g$. One can average a positive-definite
inner product to identify the real representation with its dual.
We will therefore replace $g^{-1}$ by $g$ in reciprocal character
identities below.

\subsection{The cut-algebra character}

First let $g$ be an automorphism of the undirected multigraph $G$.
Choose orientations of its edges. For an edge orbit $O$, let
$\ell_O=|O|$ and let $\eta_O\in\{1,-1\}$ be the product of the
orientation reversals along that orbit. Define
\[
 Z_G(g;q)=\Tr(g\mid A_G;q).
\]
For a disconnected graph we use the convention $Z_G=0$, and for a
single vertex with no edges put $Z_G=1$.

\begin{lemma}\label{graph:cut-character}
For a connected graph,
\begin{equation}\label{graph:cut-character-equation}
 Z_G(g;q)=
 \frac{1-q}{\prod_{C\in V/g}(1-q^{|C|})}
 \sum_{\substack{H\subseteq E,\ gH=H\\(V,H)\ \mathrm{connected}}}
 \prod_{O\subseteq H}(1-\eta_Oq^{\ell_O})
 \prod_{O\nsubseteq H}\eta_Oq^{\ell_O}.
\end{equation}
\end{lemma}

\begin{proof}
A monomial in $S_G$ is fixed by the edge permutation only if its
exponents are constant along every edge orbit. An orbit occurring
in its positive support contributes
\[
 \sum_{a\geq1}\eta_O^a q^{a\ell_O}
 =\frac{\eta_Oq^{\ell_O}}{1-\eta_Oq^{\ell_O}}.
\]
The positive supports in $S_G$ are exactly the $J$ with connected
complement. The regular Koszul quotient by $K_G$ multiplies this
trace series by $\det(1-qg\mid K_G)$. The incidence exact sequence
\[
 0\longrightarrow K_G\longrightarrow\Q^E
 \xrightarrow{\partial}\Q^V
 \longrightarrow\Q\longrightarrow0
\]
gives
\[
 \det(1-qg\mid K_G)=
 \frac{(1-q)\prod_{O\in E/g}(1-\eta_Oq^{\ell_O})}
 {\prod_{C\in V/g}(1-q^{|C|})}.
\]
Multiply the support contributions by this determinant and set
$H=E\setminus J$. The factors on $H$ and its complement are exactly
those in \eqref{graph:cut-character-equation}.
\end{proof}

\subsection{Two partition identities}

For an invariant arrow support $D$ in the doubled graph, give it the
weight
\[
 w_g(D;q)=\det(q-g\mid\Q^D)
          =\prod_{O\in D/g}(q^{|O|}-1).
\]
Let
\begin{align*}
 \mathcal D_G(g;q)&=
 \sum_{\substack{gD=D\\D\ \mathrm{acyclic}}}w_g(D;q),
 \\
 D_V(g;q)&=\det(q-g\mid\Q^V)
          =\prod_{C\in V/g}(q^{|C|}-1).
\end{align*}
Here acyclic means that the arrow support has no directed cycle.

Let $\rho$ be a $g$-invariant partition of $V$. Write
$R_{\mathrm{cross}}(\rho)$ for the number of undirected edges joining
different blocks. Order the blocks and orient these cross edges in
that order. Let $\epsilon_\rho(g)$ be the product of the signs of
the orientation reversals induced by $g$. Changing the chosen
orientations changes each reversal sign at both ends of an edge
orbit, so their product is unchanged. For an orbit of blocks choose
a representative $C$ and write $\ell_C$ for its length. The
automorphism induced on $G[C]$ is $g^{\ell_C}$.

\begin{lemma}\label{graph:partition-identities}
The following identities hold:
\begin{align}
 \frac{\mathcal D_G(g;q)}{D_V(g;q)}
 &=\sum_{g\rho=\rho}\epsilon_\rho(g)
 q^{R_{\mathrm{cross}}(\rho)}
 \prod_{C\in\rho/g}
 \frac{Z_{G[C]}(g^{\ell_C};q^{\ell_C})}
      {q^{\ell_C}-1},\label{graph:EP}\\
 \frac{q^{2R}}{D_V(g;q)}
 &=\sum_{g\rho=\rho}\epsilon_\rho(g)
 q^{R_{\mathrm{cross}}(\rho)}
 \prod_{C\in\rho/g}
 \frac{q^{\ell_Cd_C}Z_{G[C]}(g^{\ell_C};q^{-\ell_C})}
      {q^{\ell_C}-1},\label{graph:UP}
\end{align}
Here $d_C=2|E(G[C])|-|C|+1$.
Terms containing a disconnected induced block are zero.
\end{lemma}

\begin{proof}
Substitute \eqref{graph:cut-character-equation} into the right side
of \eqref{graph:EP} and multiply by $D_V(g;q)$. Choosing a connected
spanning subgraph in every block amounts to choosing an arbitrary
$g$-invariant spanning subgraph $H\subseteq E$, whose component
partition is $\rho$. Let $c_V=|V/g|$ and let $c_H$ be the number of
$g$-orbits of components of $H$. Its resulting summand is
\begin{equation}\label{graph:Whitney-summand}
 (-1)^{c_V+c_H}
 \prod_{O\subseteq H}(1-\eta_Oq^{\ell_O})
 \prod_{O\nsubseteq H}\eta_Oq^{\ell_O}.
\end{equation}
The signs from the internal incidence quotients give
$(-1)^{c_V+c_H}$; the remaining cross-edge signs are exactly
$\epsilon_\rho(g)$. This accounts for all orientation signs in
the substitution.

Collapse each vertex orbit to one vertex. The number of components
of the image of $H$ is $c_H$. An edge orbit that becomes a loop can
be included or excluded without changing $c_H$, and its two weights
sum to
$(1-\eta_Oq^{\ell_O})+\eta_Oq^{\ell_O}=1$.
Every remaining edge orbit joins two distinct vertex orbits and
can be oriented from one of them to the other, giving $\eta_O=1$.
Thus the sum of \eqref{graph:Whitney-summand} is the weighted
acyclic-orientation sum on the quotient multigraph.

To verify the last assertion explicitly, for a graph with vertex set
of size $v$, the number $a(J)$ of acyclic orientations of an edge
set $J$ is
\[
 a(J)=\sum_{H\subseteq J}(-1)^{|H|+v+c(H)}.
\]
Both sides satisfy deletion--contraction, are one on an edgeless
graph, and vanish in the presence of a loop. For the left side,
deletion--contraction follows by adding one graphical hyperplane:
the newly divided chambers correspond to the chambers of the
contracted arrangement. Multiplying this identity by
$\prod_{e\in J}(x_e-1)$ and summing over $J$ gives
\[
 \sum_Ja(J)\prod_{e\in J}(x_e-1)
 =\sum_H(-1)^{v+c(H)}
   \prod_{e\in H}(1-x_e)\prod_{e\notin H}x_e.
\]
Apply it with $x_e=q^{\ell_e}$. An invariant directed support
upstairs is acyclic exactly when its quotient orientation support
is acyclic. A quotient directed cycle lifts to a directed path
whose endpoint is a translate of its starting vertex; repeating
the path after suitable powers of $g$ closes it to a directed cycle.
In particular an arrow orbit becoming a quotient loop cannot occur
in an invariant acyclic support. This proves \eqref{graph:EP}.

For \eqref{graph:UP}, reciprocal substitution in
\eqref{graph:cut-character-equation} gives
\begin{equation}\label{graph:reciprocal-connected}
 \frac{q^{d_G}Z_G(g;q^{-1})}{q-1}
 =\frac{q^R}{D_V(g;q)}
 \sum_{\substack{gH=H\\(V,H)\ \mathrm{connected}}}
 \prod_{O\subseteq H}(q^{\ell_O}-\eta_O)
 \prod_{O\nsubseteq H}\eta_O.
\end{equation}
Assemble the connected components as before. For each edge orbit,
the two choices sum to
$(q^{\ell_O}-\eta_O)+\eta_O=q^{\ell_O}$.
Their product is $q^R$, and the outside normalization contributes
the other $q^R$. The vertex determinants and block-orbit
denominators are those of \eqref{graph:UP}.
\end{proof}

\subsection{The contraction recursion}

For a $g$-invariant totally cyclic support $K$, the exact sequence
\[
 0\longrightarrow M_K\longrightarrow\Q^K
 \xrightarrow{\partial}\Q^V
 \longrightarrow\Q^{\pi(K)}\longrightarrow0
\]
gives
\begin{equation}\label{graph:det-sequence}
 \det(q-g\mid M_K)=
 \frac{\det(q-g\mid\Q^K)\det(q-g\mid\Q^{\pi(K)})}
      {D_V(g;q)}.
\end{equation}

\begin{proposition}\label{graph:recursion}
For every connected loopless multigraph,
\begin{equation}\label{graph:CR}
 q^{d_G}Z_G(g;q^{-1})=
 \sum_{\substack{gK=K\\K\ \mathrm{totally\ cyclic}}}
 \det(q-g\mid M_K)Z_{G/\pi(K)}(g;q).
\end{equation}
\end{proposition}

\begin{proof}
Denote the right side of \eqref{graph:CR} by $T_G(g;q)$.
The weighted sum of all invariant directed supports is $q^{2R}$,
because each arrow orbit contributes
$1+(q^{\ell}-1)=q^{\ell}$.
Every directed support has a unique totally cyclic core $K$, formed
by its arrows internal to its strongly connected components.
Its remaining arrows form an acyclic support on the contracted
components. Conversely, adjoining any acyclic cross support to
such a core gives a support with that core. Hence
\begin{align*}
 \frac{q^{2R}}{D_V(g;q)}
 &=\sum_K
 \frac{\det(q-g\mid\Q^K)}{D_V(g;q)}
 \mathcal D_{G/\pi(K)}(g;q)\\
 &=\sum_K\det(q-g\mid M_K)
 \frac{\mathcal D_{G/\pi(K)}(g;q)}
      {\det(q-g\mid\Q^{\pi(K)})}.
\end{align*}
Apply \eqref{graph:EP} to each contracted graph. Its partitions are
the partitions $\rho$ of $V$ coarser than $\pi(K)$. For fixed $\rho$,
the choices of $K$ separate inside its blocks. On a block orbit of
length $\ell_C$, the determinant on a cyclically permuted sum of
spaces is
\[
 \det(q-g\mid\textstyle\bigoplus_{j=0}^{\ell_C-1}g^jM)
 =\det(q^{\ell_C}-g^{\ell_C}\mid M).
\]
Regrouping therefore gives the exact identity
\begin{equation}\label{graph:core-regrouping}
 \frac{q^{2R}}{D_V(g;q)}=
 \sum_{g\rho=\rho}\epsilon_\rho(g)
 q^{R_{\mathrm{cross}}(\rho)}
 \prod_{C\in\rho/g}
 \frac{T_{G[C]}(g^{\ell_C};q^{\ell_C})}{q^{\ell_C}-1}.
\end{equation}
For a disconnected induced block, its contraction is disconnected
for every core, and both the corresponding $T$ and $Z$ are zero.

Induct on $|V|$, the one-vertex case being immediate. Every proper
block in \eqref{graph:core-regrouping} has fewer vertices, so its
$T$ equals the corresponding reciprocal $q^{d_C}Z(q^{-1})$ by
induction. Compare \eqref{graph:core-regrouping} with
\eqref{graph:UP}. All terms except the one-block partition cancel.
That partition has denominator $q-1$ and cross factor one. Its
equality is exactly \eqref{graph:CR}.
\end{proof}

\subsection{Independent permutations of opposite arrows}

The contraction of a source--sink configuration need not retain a
chosen matching between its opposite parallel-arrow sets. We therefore
allow an automorphism $\widehat g$ of the directed doubled
configuration inducing a vertex permutation $g$, with arbitrary
independent bijections on its directed parallel-arrow sets.
The cut algebra $A_G$ is acted on through the vertex permutation,
so $Z_G(g;q)$ is defined independently of a choice of such a lift.

\begin{lemma}\label{graph:independent-arrows}
Identities \eqref{graph:EP}, \eqref{graph:UP}, and
\eqref{graph:CR} remain valid for $\widehat g$. In the support sums
and determinants the actual arrow action of $\widehat g$ is used;
in every $Z$ factor the induced vertex action is used.
\end{lemma}

\begin{proof}
Fix an orbit of ordered pairs of distinct vertices under $g$, of
length $\ell$, and suppose there are $r$ parallel arrows over each
pair. The return permutation $\widehat g^{\ell}$ on those $r$
arrows has cycle lengths $d_1,\ldots,d_h$. Invariant supports in
this orbit are unions of its arrow cycles. The sum of the weights
of all nonempty such supports is
\begin{equation}\label{graph:arrow-collapse}
 \prod_{j=1}^h\bigl(1+(q^{\ell d_j}-1)\bigr)-1
 =q^{\ell r}-1.
\end{equation}
Acyclicity depends only on which ordered vertex pairs have nonempty
support. Thus the complete acyclic-support sum is independent of
the return permutations. It can be evaluated with any lift that
preserves a pairing of opposite arrows. For such a lift
\eqref{graph:EP} is already proved. Its right side depends only on
the weighted vertex permutation: the cut characters, numbers of
cross edges, and cross-orientation sign are all unchanged by
permuting parallel labels. This proves \eqref{graph:EP} for
$\widehat g$.

The unrestricted support sum is still $q^{2R}$, independently of
the arrow cycles, and the right side of \eqref{graph:UP} has the
same vertex-only dependence. The core decomposition and the exact
sequence \eqref{graph:det-sequence} are equivariant for the actual
arrow action. Therefore the proof of
\eqref{graph:core-regrouping}, followed by the same induction,
proves \eqref{graph:CR} for $\widehat g$.
\end{proof}

\begin{theorem}[Local graph character]\label{graph:local-character}
Let $G$ be a connected loopless multigraph and let $\widehat g$ be
an automorphism of its directed doubled configuration, inducing the
vertex permutation $g$. Then the canonical normalized
minimal-extension sheaf on the face fan of $\sigma_G$ satisfies
\begin{equation}\label{graph:local-character-equation}
 \Tr(\widehat g\mid\overline{\mathcal L}_{\sigma_G};q)
 =Z_G(g;q)=\Tr(g\mid A_G;q).
\end{equation}
The same identification applies to a smooth product after removing
its orthant factor.
\end{theorem}

\begin{proof}
Write $L_G(\widehat g;q)$ for the character on the left.
By Proposition~\ref{graph:strict-bound}, all cones in the face fan
satisfy \eqref{fan:V}, so its canonical action and
Proposition~\ref{fan:duality} apply. The cellular formula and
Lemma~\ref{graph:contraction} give
\begin{equation}\label{graph:local-recursion}
 q^{d_G}L_G(\widehat g;q^{-1})=
 \sum_{\substack{\widehat gK=K\\K\ \mathrm{totally\ cyclic}}}
 \det(q-\widehat g\mid M_K)
 L_{G/\pi(K)}(\widehat g;q).
\end{equation}
The quotient normal representation in the cellular formula is
dual to $M_K$; their characteristic polynomials agree because
these are finite rational representations. Smooth coordinates
contribute no reduced stalk factor, by Lemma~\ref{fan:smooth}.

Induct on the dimension of the cone. The zero cone has both
characters equal to one. A nonempty totally cyclic support
contains a directed cycle, so $\dim M_K>0$ and $\tau_K$ is a
proper face. Its nontrivial contracted graph factor therefore has
smaller dimension. By induction its local character is the
corresponding $Z$ character. The empty support contributes
$L_G$ itself in \eqref{graph:local-recursion} and contributes
$Z_G$ in \eqref{graph:CR}. Subtracting these two recursions gives
\[
 q^{d_G}f(q^{-1})=f(q),\qquad
 f(q)=L_G(\widehat g;q)-Z_G(g;q).
\]
Both summands of $f$ are concentrated in nonnegative degrees
strictly less than $d_G/2$, by
Proposition~\ref{graph:strict-bound} and
Lemma~\ref{graph:cographic-degree}. Its reciprocal is concentrated
strictly above $d_G/2$. Hence the equality forces $f=0$.
The smooth-product assertion follows again from
Lemma~\ref{fan:smooth}.
\end{proof}

\section{Transportation polytopes and primitive characters}\label{sec:transportation}

\subsection{Symmetric functions and cycle indices}

Let $U$ and $V$ be independent alphabets. Put
\[
 \mathcal S(U)=\Q[p_1(U),p_2(U),\ldots]
\]
and define $\mathcal S(V)$ similarly. These rings are graded by
$\deg p_j(U)=\deg p_j(V)=j$. For a partition
$\lambda=(1^{m_1}2^{m_2}\cdots)$, put
\[
 p_\lambda(U)=\prod_j p_j(U)^{m_j},
 \qquad z_\lambda=\prod_j j^{m_j}m_j!.
\]
If $f$ is a class function on $S_a\times S_b$ with values in
$\Q(t)$, its Frobenius characteristic is
\begin{equation}\label{cycle:frobenius}
 \Frob(f)=
 \sum_{\lambda\vdash a,\ \mu\vdash b}
 \frac{f(\lambda,\mu)}{z_\lambda z_\mu}
 p_\lambda(U)p_\mu(V).
\end{equation}
Equivalently, this is the sum over all $(\sigma,\tau)\in
S_a\times S_b$, divided by $a!b!$. The same definition, with one
factor for each alphabet, applies to a product of symmetric groups.

For a finite graded rational $S_a\times S_b$-representation
$W=\bigoplus_{j\ge0}W_j$, its Frobenius characteristic has the expansion
\begin{equation}\label{cycle:schur}
 \Frob(W;q)=
 \sum_{j,\lambda,\mu}
 \dim\Hom_{S_a\times S_b}
       (S^\lambda\boxtimes S^\mu,W_j)\,
 q^j s_\lambda(U)s_\mu(V).
\end{equation}
Here $S^\lambda$ is the irreducible representation indexed by
$\lambda$, and $s_\lambda$ is its Schur function.
In particular all multiplicities in \eqref{cycle:schur} are
nonnegative integers. We use also the tableau definition
$s_\lambda(U)=\sum_T u^{\operatorname{wt}(T)}$, where $T$ runs
over semistandard tableaux of shape $\lambda$. It shows that
Schur-positive functions remain coefficientwise nonnegative on
expansion into monomials in the alphabet letters.

On symmetric functions with coefficients in $\Q(t)$ define
\begin{equation}\label{cycle:adams}
 \psi_\ell(t)=(-1)^{\ell-1}t^\ell,\qquad
 \psi_\ell(p_j(U))=p_{\ell j}(U),\qquad
 \psi_\ell(p_j(V))=p_{\ell j}(V).
\end{equation}
The rule for $t$ is the signed convention of \cite[Section~6.2]{MR19}.
Any auxiliary variable recording a positive degree satisfies
$\psi_\ell(z)=z^\ell$. These operations obey
$\psi_\ell\psi_m=\psi_{\ell m}$; for $t$ this follows from
\[
 (-1)^{m-1}(-1)^{m(\ell-1)}=(-1)^{\ell m-1}.
\]
In a completion by a positive degree, set
\begin{equation}\label{cycle:plethystic}
 \Exp_\psi(f)=\exp\left(\sum_{\ell\ge1}
                            \frac{\psi_\ell(f)}{\ell}\right),
 \qquad
 \Log_\psi(A)=
 \sum_{\ell\ge1}\frac{\mu(\ell)}{\ell}\psi_\ell(\log A).
\end{equation}
Here $\mu$ is the arithmetic Möbius function.
The constant term of $f$ is zero and that of $A$ is one.
Möbius inversion, using
$\sum_{d\mid r}\mu(d)=\delta_{r1}$, proves that these two
operations are inverse. In this section they are applied in a
commutative algebra attached to a single ray.

\subsection{Thin supports and their factorization}

Let $I$ and $J$ be finite sets of sizes $a$ and $b$.
After choosing standard labels, we also use $a,b$ as subscripts
in place of $I,J$.
Fix an integer $k\ge1$ and put
\[
 \mathcal E=I\times J\times\{1,\ldots,k\}.
\]
An element $(i,j,c)$ is an arrow $i\to j$. Write
$n=a+b$ and $E=kab$. The group $S_I\times S_J$ acts on the
vertices and arrows, preserving the last arrow label.
For an arrow support $H\subseteq\mathcal E$, a vertex subset
$S\subseteq I\sqcup J$ is \emph{successor-closed} if no arrow
of $H$ leaves $S$. Put
\[
 A(S)=|S\cap I|,\quad B(S)=|S\cap J|,\quad
 \mu(S)=\frac{A(S)}{A(S)+B(S)}
\]
for $S\ne\varnothing$. When $I\sqcup J\ne\varnothing$, call $H$
\emph{semistable} if $\mu(S)\le\mu(I\sqcup J)$ for every nonempty
successor-closed $S$. The unique support on the empty vertex set
is declared semistable.

When $a,b>0$, let $\partial:\Q^{\mathcal E}\to
\Q^{I\sqcup J}$ send an arrow $i\to j$ to $e_i-e_j$, and set
\begin{equation}\label{poly:transportation}
 \theta_i=b\quad(i\in I),\qquad
 \theta_j=-a\quad(j\in J),\qquad
 P_{I,J;k}=\{x\ge0:\partial x=\theta\}.
\end{equation}
The flow feasibility criterion used for graph cones shows that
$H$ is semistable precisely when there is a point of
$P_{I,J;k}$ supported on $H$: for a successor-closed $S$ the
condition is
\[
 \theta(S)=bA(S)-aB(S)\le0.
\]
The point with every arrow coordinate $1/k$ is strictly
positive. The equations at the sources bound every coordinate,
so $P_{I,J;k}$ is a bounded polytope of dimension
\begin{equation}\label{poly:dimension}
 D=E-n+1.
\end{equation}
The strictly positive point identifies its affine span
equivariantly with $W=\ker\partial$. Its minimizing normal fan
$\Delta_{I,J;k}$ is a complete fan in $W^*$.

For $g=(\sigma,\tau)\in S_I\times S_J$, write
$\chi_{I,J}(g)=\sgn(\sigma)\sgn(\tau)$ and define
\begin{equation}\label{poly:semistable-character}
 \mathcal F_{I,J;k}(g;t)=
 \chi_{I,J}(g)t^{n-E}
 \frac{\displaystyle
       \sum_{\substack{gH=H\\H\text{ semistable}}}
          \det(t^2-g\mid\Q^H)}
      {\det(t^2-g\mid\Q^{I\sqcup J})}.
\end{equation}
For $a=0$ or $b=0$ there are no arrows. We use the same formula
with its single empty support, and put $\mathcal F_{\varnothing,
\varnothing;k}=1$. The transportation fan and the dimension
\eqref{poly:dimension} will only be used when both sets are
nonempty.

\begin{lemma}[The ordered support filtration]\label{poly:hn}
Every support $H$ has a unique ordered partition
\[
 I\sqcup J=C_1\sqcup\cdots\sqcup C_s
\]
such that $C_1\sqcup\cdots\sqcup C_r$ is successor-closed for
each $r$, the induced support on each $C_r$ is semistable, and
\[
 \mu(C_1)>\mu(C_2)>\cdots>\mu(C_s).
\]
Every automorphism of $H$ preserving $I$ and $J$ fixes each
$C_r$ individually.
\end{lemma}

\begin{proof}
If $I\sqcup J=\varnothing$, take the empty partition. Otherwise,
choose a nonempty successor-closed subset of maximal slope.
The union of two such subsets is again of maximal slope.
Indeed, their intersection is successor-closed, and additivity
of $A$ and $A+B$ in the inclusion--exclusion identity forces
the slope of their union to be at least the maximal slope.
It cannot be larger by maximality; if the intersection is
nonempty, its slope must equal the same value as well.
There is therefore a unique largest subset $C_1$ of maximal
slope. It is semistable by its definition.

Apply the construction to the induced support on the
complement. If its largest slope were at least $\mu(C_1)$,
the inverse image of a subset of that slope, together with
$C_1$, would be successor-closed in $H$. Its slope would
either exceed the maximal slope or equal it on a larger
subset. Both possibilities are excluded. Repetition gives
the required partition.

For uniqueness, suppose a partition with the stated
properties is given, and let $S$ be a nonempty successor-closed subset.
Each nonempty intersection $S\cap C_r$ is successor-closed
in the induced support on $C_r$. Semistability therefore bounds
its slope by $\mu(C_r)$. The slope of $S$
is the weighted average of these slopes, and hence is at
most $\mu(C_1)$. Equality implies $S\subseteq C_1$, because
the remaining block slopes are strictly smaller.
Thus $C_1$ is exactly the largest maximal-slope subset
constructed above. Induction proves uniqueness of all
blocks. An automorphism preserves this construction.
\end{proof}

Let $\Omega$ be an integral alternating form on a lattice, and
let $\alpha,\beta$ be lattice vectors with
$\Omega(\alpha,\beta)=k>0$, and use the multiplication
\[
 X^uX^v=t^{\Omega(u,v)}X^{u+v}.
\]
All alphabet letters are central. Define the axis series
\begin{equation}\label{poly:axis}
 \mathcal E(U;X^\alpha)
   =\prod_{u\in U}\prod_{j\ge0}
       (1+u\,t^{-1-2j}X^\alpha).
\end{equation}
It may equivalently be defined by
\[
 \log\mathcal E(U;X^\alpha)=
 \sum_{\ell\ge1}
 \frac{(-1)^{\ell-1}p_\ell(U)}
      {\ell(t^\ell-t^{-\ell})}X^{\ell\alpha}.
\]
On an axis, formula \eqref{poly:semistable-character} gives
a factor $(-1)^{\ell-1}/(t^\ell-t^{-\ell})$ for a vertex
cycle of length $\ell$. The Frobenius characteristic
therefore recovers exactly \eqref{poly:axis}.

For coprime $p,r>0$, put
\begin{equation}\label{poly:ray-series}
 \mathcal A_{p,r}(U,V,z;t)=
 1+\sum_{m\ge1}z^m
     \Frob(\mathcal F_{mp,mr;k}(\,\cdot\,;t)).
\end{equation}

\begin{proposition}[Support factorization]\label{poly:factorization}
In the completion by the sum of the $\alpha$ and $\beta$
coordinates,
\begin{multline}\label{poly:ordered-product}
 \mathcal E(U;X^\alpha)\mathcal E(V;X^\beta)\\
 =
 \mathcal E(V;X^\beta)
 \left(\prod_{p/r\text{ increasing}}
       \mathcal A_{p,r}(U,V,X^{p\alpha+r\beta};t)\right)
 \mathcal E(U;X^\alpha).
\end{multline}
Only coprime $p,r>0$ occur in the product.
\end{proposition}

\begin{proof}
Set $q=t^2$. For a $g$-invariant support, an arrow orbit of
length $\ell$ contributes $q^\ell-1$ to
$\det(q-g\mid\Q^H)$. Summing over every support, without a
semistability condition, gives
\begin{equation}\label{poly:all-supports}
 \sum_{gH=H}\det(q-g\mid\Q^H)
   =\prod_{O\in\mathcal E/g}\bigl(1+(q^{|O|}-1)\bigr)
   =q^E.
\end{equation}

Now group these supports by the partition in
Lemma~\ref{poly:hn}. Its blocks are individually $g$-stable.
An arrow from an earlier block to a later block must be
absent. Arrows in the other direction are unrestricted,
and their invariant supports sum to $q$ to the power of
the number of these arrows. Inside each block the support
is semistable. Conversely these conditions produce exactly
the supports with the prescribed filtration, by uniqueness
in Lemma~\ref{poly:hn}.

List the blocks in the reverse order. For two blocks with
charges $(a_1,b_1)$ and $(a_2,b_2)$, written left to right,
there are $ka_1b_2$ allowed cross arrows. Their contribution,
including the part of the normalization $t^{n-E}$ involving
these blocks, is
\begin{equation}\label{poly:cross-phase}
 q^{ka_1b_2}t^{-k(a_1b_2+a_2b_1)}
       =t^{k(a_1b_2-a_2b_1)}.
\end{equation}
This is $\smash{t^{\Omega(a_1\alpha+b_1\beta,\,
a_2\alpha+b_2\beta)}}$. The sign character and the vertex
determinant split over the individually stable blocks.
Thus the normalized sum over a fixed filtration is precisely
the corresponding based-torus product of its semistable
block sums.

Frobenius characteristics turn induction over disjoint
label subsets into multiplication. In detail, summing over
all choices of blocks of given source and sink sizes
introduces the binomial coefficients counting those
choices; division by $a!b!$ in
\eqref{cycle:frobenius} leaves the product of the block
normalizations. The block slopes in reverse filtration
order are increasing. Hence the support sum becomes the
right side of \eqref{poly:ordered-product}.
On the left, the two axis normalizations multiply to
$\chi_{I,J}(g)t^n/\det(q-g\mid\Q^{I\sqcup J})$.
The quantum multiplication contributes $t^{kab}$.
By \eqref{poly:all-supports}, this is the normalized sum
over all supports. Equality of each homogeneous
Frobenius characteristic proves the proposition.
\end{proof}

\subsection{The positive-flow core}

Assume $a,b>0$ throughout this subsection.
A support $K$ will be called a \emph{positive-flow support}
if a point of $P_{I,J;k}$ has support exactly $K$.
Its connected components refer to the underlying
undirected graph. Such a component $C$ is balanced:
\begin{equation}\label{poly:balance}
 b\,|C\cap I|=a\,|C\cap J|.
\end{equation}
The components partition all vertices, because every
source and every sink has a nonzero prescribed supply.
If $C$ is balanced, put $a_C=|C\cap I|$ and
$b_C=|C\cap J|$. Both are positive, and
$a/a_C=b/b_C=:s_C>0$. Thus the restriction of the
global supply to $C$ is $s_C$ times the normalized
supply $(b_C,-a_C)$ for its own transportation polytope.
Multiplication of a flow by $s_C$ identifies their
positive supports and their normal fans.

\begin{lemma}[Core decomposition]\label{poly:core}
A semistable support $H$ has a unique maximal positive-flow
support $K\subseteq H$. Every arrow of $H$ whose endpoints
lie in one component of $K$ belongs to $K$. The remaining
arrows form a directed acyclic support between the
components of $K$.

Conversely, the union of positive-flow supports on balanced
blocks with any directed acyclic support between those
blocks is semistable, and its maximal positive-flow support
is the given union.
\end{lemma}

\begin{proof}
Let $K$ be the union of the supports of all feasible flows
supported on $H$. Since $H$ is finite, averaging finitely
many witnessing flows gives one feasible flow positive on
every arrow of $K$. Thus $K$ itself is a positive-flow
support and is uniquely maximal.

Suppose an arrow $i\to j$ of $H$ has endpoints in one
component of $K$. Choose an undirected path in $K$ from
$j$ to $i$. Add a small positive amount on the arrow
$i\to j$ and add signed amounts on the path to cancel the
resulting divergence. All path coordinates were strictly
positive, so a sufficiently small amount leaves every
coordinate nonnegative. This produces a feasible flow
positive on the additional arrow, which must belong to
$K$.

If the remaining arrows contained a directed cycle after
the components of $K$ were contracted, place the same
small positive flow on its cross arrows. Correct the
divergence inside each component along undirected
positive-flow paths. Again positivity is preserved for
a sufficiently small amount. This would enlarge $K$,
a contradiction.

For the converse, extend the prescribed positive flows
by zero on the cross arrows. The result is feasible.
Any other feasible flow induces a nonnegative circulation
on the contracted cross support, since every block is
balanced. A directed acyclic graph has no nonzero
nonnegative circulation: a source has no incoming flow
and hence no outgoing flow, and induction deletes all
vertices. Therefore every cross coordinate remains zero.
\end{proof}

Let
\[
 \mathcal R_{I,J;k}
   =\overline{\mathcal L(\Delta_{I,J;k})},\qquad
 R_{I,J;k}(g;q)=\Tr(g\mid\mathcal R_{I,J;k};q).
\]
The modules $\mathcal R_{I,J;k}$ are finite graded representations
constructed by the preceding fan theory. Relabeling gives an
$S_a\times S_b$-module $\mathcal R_{a,b;k}$. If $C$ is a
balanced vertex block, abbreviate the corresponding
objects to $\mathcal R_C$ and $R_C$, and put
$\chi_C=\chi_{C\cap I,C\cap J}$.

For a positive-flow support $K$ with $gK=K$, let $\pi(K)$ be its
component partition and set
\[
 M_K=\ker(\partial:\Q^K\longrightarrow\Q^{I\sqcup J}).
\]
The incidence exact sequence gives
\begin{equation}\label{poly:determinant-sequence}
 \frac{\det(q-g\mid\Q^K)}
      {\det(q-g\mid\Q^{I\sqcup J})}
 =
 \frac{\det(q-g\mid M_K)}
      {\det(q-g\mid\Q^{\pi(K)})}.
\end{equation}
The face of $P_{I,J;k}$ whose relative interior has
support $K$ has tangent space $M_K$.
Its normal cone is generated by the coordinate classes
outside $K$ in $\Q^{\mathcal E}/\im\partial^T$.
The relations between those generators are exactly
$\im\partial^T\cap\Q^{\mathcal E\setminus K}$.
The image of a vertex potential under $\partial^T$ lies in this
intersection precisely when the potential is constant on every
connected component of $K$. Its differences therefore vanish
on every unused internal arrow,
whose coordinate gives an independent smooth orthant
factor. On the cross arrows its relations are the
incidence relations of the contracted graph.
For components $C,D$ of $K$, the numbers of arrows in
the two cross directions are equal:
\[
 k|C\cap I|\,|D\cap J|
   =k|D\cap I|\,|C\cap J|.
\]
Let $G_{\pi(K)}$ be this symmetric contracted graph, with
the indicated undirected multiplicities. Every normal cone therefore
satisfies \eqref{fan:V}; the normalized action and
Proposition~\ref{fan:duality} apply to $\Delta_{I,J;k}$. The cellular
formula of Proposition~\ref{fan:cellular} and the local
character identification of
Theorem~\ref{graph:local-character} therefore apply.
The quotient normal space is dual to the face tangent
space $M_K$. Their characteristic polynomials agree
for a finite rational group action, so they give
\begin{equation}\label{poly:global-character}
 R_{I,J;k}(g;q)
 =
 \sum_{\substack{gK=K\\K\text{ a positive-flow support}}}
 \det(q-g\mid M_K)\,
 Z_{G_{\pi(K)}}(g;q).
\end{equation}
The determinant retains the actual arrow action. In the
$Z$ factor only the induced vertex action is needed,
by the independent-arrow part of
Theorem~\ref{graph:local-character}.

\subsection{The balanced-partition identity}

Call a partition $\rho$ of $I\sqcup J$ \emph{balanced}
if every block satisfies \eqref{poly:balance}.
For a balanced partition set
\[
 R_{\rm cr}(\rho)
   =\sum_{\{C,D\}\subset\rho}
           k|C\cap I|\,|D\cap J|.
\]
For each unordered pair the displayed number is
independent of the order of $C,D$. It is half the number
of original arrows between different blocks.
If $g\rho=\rho$, let $\epsilon_\rho(g)$ be the
cross-orientation character of the symmetric graph on
the blocks: order the blocks, orient every cross edge
in that order, and take the product of the signs of
the orientation reversals under $g$. Changing the
order conjugates the signed permutation matrix and
leaves this character unchanged. In a block orbit
$\mathcal O\in\rho/g$, choose a representative $C$ and
write $\ell_C=|\mathcal O|$.

\begin{proposition}[Balanced partitions]\label{poly:partitions}
For $a,b>0$ one has the following identity of rational
class functions:
\begin{equation}\label{poly:finite-partition}
 \begin{split}
 &\frac{\displaystyle
       \sum_{\substack{gH=H\\H\text{ semistable}}}
            \det(q-g\mid\Q^H)}
       {\det(q-g\mid\Q^{I\sqcup J})}\\
 &\quad=
 \sum_{\substack{g\rho=\rho\\\rho\text{ balanced}}}
 \epsilon_\rho(g)q^{R_{\rm cr}(\rho)}
 \prod_{\mathcal O\in\rho/g}
       \frac{R_C(g^{\ell_C};q^{\ell_C})}
            {q^{\ell_C}-1}.
 \end{split}
\end{equation}
\end{proposition}

\begin{proof}
Apply Lemma~\ref{poly:core}. For a fixed invariant core
$K$, summing over the extra acyclic cross support and
using \eqref{poly:determinant-sequence} gives
\begin{equation}\label{poly:core-dag-sum}
 \sum_{\substack{gK=K\\K\text{ positive-flow}}}
 \det(q-g\mid M_K)
 \frac{\mathcal D_{G_{\pi(K)}}(g;q)}
      {\det(q-g\mid\Q^{\pi(K)})}.
\end{equation}
Here $\mathcal D$ is the weighted invariant acyclic-support sum
of the preceding graph section. It is evaluated on
the actual permutations of the directed arrows.
Its partition formula, \eqref{graph:EP},
applies to these permutations.

A partition of the vertices of $G_{\pi(K)}$ groups
components of $K$ into larger blocks. Their unions
form a balanced partition $\rho$ of the original
vertices. The cross multiplicity between two such
unions is
\[
 \sum_{\substack{C\subset C'\\D\subset D'}}
         k|C\cap I|\,|D\cap J|
       =k|C'\cap I|\,|D'\cap J|.
\]
Consequently the cross power $q^{R_{\rm cr}(\rho)}$
and the orientation character $\epsilon_\rho(g)$
depend only on $\rho$, not on the component
refinement given by $K$.

Fix $\rho$ and a block orbit of length $\ell$ with
representative $C$. The restrictions of $K$ to the
blocks of this orbit are determined by its
restriction $K_C$ to $C$, which is fixed by
$g^\ell$. For a vector space $U$ and a cyclic
permutation of $\ell$ copies whose return map is
$h$, direct block elimination gives
\begin{equation}\label{cycle:induced-determinant}
 \det(q-g\mid U\oplus gU\oplus\cdots\oplus
                         g^{\ell-1}U)
        =\det(q^\ell-h\mid U).
\end{equation}
Apply this to the tangent spaces of the components
of $K_C$. The factor attached to this block orbit
in \eqref{poly:core-dag-sum}, after inserting the
partition formula, is
\[
 \frac{1}{q^\ell-1}
 \sum_{\substack{g^\ell K_C=K_C\\K_C\text{ positive-flow}}}
 \det(q^\ell-g^\ell\mid M_{K_C})\,
 Z_{G_{\pi(K_C)}}(g^\ell;q^\ell).
\]
By \eqref{poly:global-character}, this is
$R_C(g^\ell;q^\ell)/(q^\ell-1)$.
Multiplication over all block orbits, followed by
summation over $\rho$, proves
\eqref{poly:finite-partition}.
\end{proof}

\begin{theorem}[The full primitive character]\label{cycle:primitive}
For $a,b>0$ set $D=kab-a-b+1$ and define
\begin{equation}\label{cycle:positive-character}
 P_{a,b;k}(U,V;t)=
 t^{-D}\Frob\!\left(
   (\sgn_{S_a}\boxtimes\sgn_{S_b})\otimes
                 \mathcal R_{a,b;k};t^2\right).
\end{equation}
For every coprime $p,r>0$,
\begin{equation}\label{cycle:primitive-identity}
 (t-t^{-1})\Log_\psi\mathcal A_{p,r}(U,V,z;t)
   =\sum_{m\ge1}z^m P_{mp,mr;k}(U,V;t).
\end{equation}
Each $P_{a,b;k}$ is a finite Schur-positive Laurent
polynomial. Its $t$-exponents lie in $[-D,D]$ and
are congruent to $D$ modulo $2$.
\end{theorem}

\begin{proof}
Multiply \eqref{poly:finite-partition} by
$\chi_{I,J}(g)t^{n-E}$ and set $q=t^2$.
For a block $C$, put
\[
 n_C=|C|,\quad E_C=k|C\cap I|\,|C\cap J|,
 \quad D_C=E_C-n_C+1.
\]
The equality
\[
 n=\sum_{\mathcal O}\ell_C n_C,\qquad
 E=\sum_{\mathcal O}\ell_C E_C+2R_{\rm cr}(\rho)
\]
cancels all cross powers:
\begin{equation}\label{cycle:cross-cancel}
 t^{n-E}q^{R_{\rm cr}(\rho)}
        =\prod_{\mathcal O}t^{\ell_C(n_C-E_C)}.
\end{equation}
The vertex permutation signs satisfy
\begin{equation}\label{cycle:vertex-sign}
 \chi_{I,J}(g)=
 \prod_{\mathcal O}
   (-1)^{(\ell_C-1)n_C}\chi_C(g^{\ell_C}).
\end{equation}
Indeed, moving $\ell_C$ copies of a set of $n_C$
vertices cyclically has determinant
$(-1)^{(\ell_C-1)n_C}$, after which the return
permutation acts on the representative block.

Order the blocks consecutively by their $g$-orbits.
No orientation reversal occurs between two different
block orbits. Within an orbit of length $\ell_C$,
each pair of blocks has cross multiplicity $E_C$.
The sign of the block cycle is $(-1)^{\ell_C-1}$.
It follows that
\begin{equation}\label{cycle:cross-sign}
 \epsilon_\rho(g)=
 \prod_{\mathcal O}(-1)^{(\ell_C-1)E_C}.
\end{equation}
Combining \eqref{cycle:cross-cancel}--\eqref{cycle:cross-sign},
the factor for one block orbit is
\begin{equation}\label{cycle:block-factor}
 (-1)^{(\ell_C-1)(n_C-E_C)}
 t^{\ell_C(n_C-E_C)}
 \chi_C(g^{\ell_C})
 \frac{R_C(g^{\ell_C};t^{2\ell_C})}
      {t^{2\ell_C}-1}.
\end{equation}
Put $h=g^{\ell_C}|_C$. The displayed factor is the
$\ell_C$th substitution \eqref{cycle:adams} of the single-block weight
\[
 \chi_C(h)\,
 \frac{t^{n_C-E_C}R_C(h;t^2)}{t^2-1}
   =\frac{\chi_C(h)t^{-D_C}R_C(h;t^2)}
           {t-t^{-1}}.
\]

To take Frobenius characteristics, consider a cycle of $\ell$
blocks, each with $a$ source and $b$ sink labels.
There are $(\ell a)!(\ell b)!/(a!b!)^\ell$ ordered block
decompositions. For a fixed return permutation $h$ on the first
block, the first $\ell-1$ block bijections have
$(a!b!)^{\ell-1}$ choices; the last is determined by $h$.
Dividing by the $\ell$ choices of cyclic starting block and by
the Frobenius factorials gives
\[
 \frac{(\ell a)!(\ell b)!}{(a!b!)^\ell}
 \frac{(a!b!)^{\ell-1}}{\ell(\ell a)!(\ell b)!}
 =\frac{1}{\ell\,a!b!}.
\]
A $j$-cycle of $h$ becomes an $\ell j$-cycle of the global
permutation, giving $p_j\mapsto p_{\ell j}$ in each alphabet.
Unordered collections of $m_\ell$ block cycles contribute
$1/m_\ell!$. Fix coprime $p,r>0$ and let
\[
 f=\frac{\sum_{m\ge1}z^mP_{mp,mr;k}}{t-t^{-1}}
\]
be the Frobenius series of the single-block weights on this ray.
The total contribution of its block cycles is
\[
 \prod_{\ell\ge1}
   \sum_{m_\ell\ge0}
    \frac{1}{m_\ell!}
    \left(\frac{\psi_\ell(f)}{\ell}\right)^{m_\ell}
 =\exp\left(\sum_{\ell\ge1}
                  \frac{\psi_\ell(f)}{\ell}\right).
\]
The weight of each cycle is \eqref{cycle:block-factor}, so
\eqref{poly:finite-partition} reads
\[
 \mathcal A_{p,r}=\Exp_\psi(f).
\]
Applying \eqref{cycle:plethystic} proves
\eqref{cycle:primitive-identity}.

The representation $\mathcal R_{a,b;k}$ is an
actual finite graded representation. Tensoring
with either sign representation leaves it an
actual representation, so \eqref{cycle:schur}
proves Schur positivity. Its grading is
nonnegative. Complete-fan duality
(Proposition~\ref{fan:duality}) identifies degrees
$j$ and $D-j$ dually, so no degree above $D$
occurs. The shift $t^{-D}$ and substitution
$q=t^2$ give precisely the exponent bounds
and parity stated in the theorem.
\end{proof}

\section{Positive quantum strings}\label{sec:strings}

\subsection{Elementary and complete strings}

Let $L$ be a lattice with integral alternating
form $\Omega$, and let $C\subset L\otimes_\Z\R$ be a pointed
rational cone. Choose an integral linear charge
$\kappa$ strictly positive on
$(C\cap L)\setminus\{0\}$. Work over
$\K=\Q((t^{-1}))$ in the $\kappa$-completion of the algebra
$\bigoplus_{a\in C\cap L}\K X^a$, with multiplication
\[
 X^uX^v=t^{\Omega(u,v)}X^{u+v}.
\]
For a root $p\in(C\cap L)\setminus\{0\}$, an integer $h$,
and a central variable $u$, define
\begin{equation}\label{local:atoms}
 \mathsf E_{p,h}(u)=
       \prod_{j\ge0}(1+u\,t^{h-2j}X^p),
 \qquad
 \mathsf H_{p,h}(u)=
       \prod_{j\ge0}(1-u\,t^{h-2j}X^p)^{-1}.
\end{equation}
Their coefficients converge as Laurent series
in $t^{-1}$. The argument $u=1$ is omitted.
The ordinary logarithms, in the commutative
subalgebra of the ray $\R_{\ge0}p$, are
\begin{equation}\label{local:atom-logs}
 \begin{split}
 \log\mathsf E_{p,h}(u)
   &=\sum_{\ell\ge1}
    \frac{(-1)^{\ell-1}u^\ell t^{\ell(h+1)}}
         {\ell(t^\ell-t^{-\ell})}X^{\ell p},\\
 \log\mathsf H_{p,h}(u)
   &=\sum_{\ell\ge1}
    \frac{u^\ell t^{\ell(h+1)}}
         {\ell(t^\ell-t^{-\ell})}X^{\ell p}.
 \end{split}
\end{equation}
We call a factor in \eqref{local:atoms} an
\emph{atom}. Its type is $\varepsilon=1$
for $\mathsf E$ and $\varepsilon=0$ for
$\mathsf H$.

Let $\omega$ be the usual involution on
symmetric functions:
\[
 \omega(p_j)=(-1)^{j-1}p_j,\qquad
 \omega(s_\lambda)=s_{\lambda'}.
\]
Applying it in an input alphabet changes the
corresponding $\mathsf E$ axis series into
an $\mathsf H$ axis series, by
\eqref{local:atom-logs}.

\begin{lemma}\label{local:omega-adams}
Suppose $f$ is homogeneous of total degree $K$
in a collection of alphabets on which $\omega$
acts. Then
\begin{equation}\label{local:omega-sign}
 \omega\psi_\ell(f)
      =(-1)^{(\ell-1)K}\psi_\ell(\omega f).
\end{equation}
\end{lemma}
\begin{proof}
For a product of power sums of total degree
$K$, with $r$ power-sum factors, the sign
on the left is $(-1)^{\ell K-r}$.
The sign contributed by $\omega$ on the
right is $(-1)^{K-r}$. Their ratio is
$(-1)^{(\ell-1)K}$. Power-sum monomials
form a basis, proving the assertion.
\end{proof}

\begin{proposition}[Two-atom factorization]\label{local:two-atoms}
Let $\Omega(\alpha,\beta)=k>0$. For arbitrary
integers $h_\alpha,h_\beta$ and arbitrary
choices of $\mathsf E$ or $\mathsf H$ type,
the product of the corresponding atoms on
$\alpha,\beta$ factors, in the opposite
angular order, into the same two boundary
atoms and positive integral multiplicities
of atoms on roots $a\alpha+b\beta$, $a,b>0$.
At each bounded root degree only finitely
many output atoms occur.

An atom obtained using $a$ copies of the
first input and $b$ copies of the second has
parameter satisfying
\begin{equation}\label{local:energy-two}
 h_{\rm out}\le
       a h_\alpha+b h_\beta+kab.
\end{equation}
Its type is
\begin{equation}\label{local:type-two}
 \varepsilon_{\rm out}
      \equiv kab+a\varepsilon_\alpha
                    +b\varepsilon_\beta\pmod2.
\end{equation}
\end{proposition}

\begin{proof}
First give the two inputs independent alphabets and use the
normalized parameter $-1$. Proposition~\ref{poly:factorization} identifies the
ray factors, and Theorem~\ref{cycle:primitive}
identifies their full plethystic logarithms
with Schur-positive Laurent polynomials.
Apply $\omega$ to each alphabet of
$\mathsf H$ type. It is an automorphism
of the coefficient ring, so it preserves
the ordered factorization identity.

Expand the resulting primitive polynomial
into Schur functions, and then into
alphabet monomials. Consider one term
$t^r M$ of multiplicity one, where $M$
includes the torus monomial on the output
ray. Let $K$ be its total degree in the
$\mathsf H$-marked alphabets.
In the ordinary logarithm of the ray
factor, its contribution is
\begin{equation}\label{local:primitive-log}
 \sum_{\ell\ge1}
 \frac{(-1)^{(\ell-1)(r-1+K)}
           t^{\ell r}M^\ell}
      {\ell(t^\ell-t^{-\ell})}.
\end{equation}
Indeed, the substitution of
$t^r/(t-t^{-1})$ contributes
$(-1)^{(\ell-1)(r-1)}$; moving $\omega$
through $\psi_\ell$ contributes the
additional sign in
Lemma~\ref{local:omega-adams}.
By \eqref{local:atom-logs}, expression
\eqref{local:primitive-log} is the
logarithm of an $\mathsf E$ atom if
$r-1+K$ is odd, and of an $\mathsf H$
atom if it is even. Its parameter is
$r-1$.

All multiplicities are nonnegative:
$\omega$ conjugates Schur partitions,
and the monomial coefficients of a
Schur function are nonnegative.
Now specialize each input alphabet to
the single central letter
$u_\alpha t^{h_\alpha+1}$ or
$u_\beta t^{h_\beta+1}$, as appropriate.
The central colors $u_\alpha,u_\beta$
may then be specialized to arbitrary central color monomials,
including monomials sharing variables; setting them to one gives
the uncolored statement. These are ordinary specializations of
the established identity. For a term of bidegree
$(a,b)$ it changes the output parameter
to
\begin{equation}\label{local:output-parameter}
 h_{\rm out}=r-1+a(h_\alpha+1)+b(h_\beta+1).
\end{equation}
The factor type already determined by
\eqref{local:primitive-log} is unchanged
by this specialization.

The dimension of the relevant
transportation polytope is
$D=kab-a-b+1$. Theorem~\ref{cycle:primitive}
gives $-D\le r\le D$ and $r\equiv D
\pmod2$. Inserting the upper bound in
\eqref{local:output-parameter} proves
\eqref{local:energy-two}. Moreover
\[
 K=a(1-\varepsilon_\alpha)
       +b(1-\varepsilon_\beta).
\]
Thus $r-1+K\equiv
kab+a\varepsilon_\alpha+b\varepsilon_\beta$,
which proves \eqref{local:type-two}.
Each fixed bidegree uses a finite
representation and a finite symmetric
function. There are finitely many
bidegrees in a bounded root degree,
so the output there is finite.
\end{proof}

When $\Omega(\alpha,\beta)=0$, all factors
on the two rays commute and they may be
interchanged without producing interior
atoms. For positive pairing, $\Gamma=\Z\alpha+\Z\beta$ is a
rank-two sublattice of $L$, and the identity holds in its based torus.
A coprime pair $(p,r)$ gives a primitive ray generator in $\Gamma$;
the vector $p\alpha+r\beta$ may be nonprimitive in $L$.
All pairings use the actual form $\Omega$.
Commuting factors on the same ambient ray are grouped together.

\subsection{Finite reordering}

Suppose $C$ has dimension two and the
restriction of $\Omega$ is nonzero.
Order its rays by $\prec$ so that
$\Omega(a,b)<0$ whenever the ray of
$a$ precedes the distinct ray of $b$.
An adjacent pair in the reverse order
therefore has positive pairing.

\begin{lemma}[Finite reordering]\label{local:finite}
For every positive integer $B$, every finite word of atoms with roots
in $C$ can be rewritten, modulo roots
of charge greater than $B$, as a finite
positive word whose rays are in
$\prec$ order.
\end{lemma}

\begin{proof}
Discard roots of charge greater than
$B$. For an adjacent inverted pair
of roots $\alpha,\beta$, put
$s=\kappa(\alpha)+\kappa(\beta)$.
If $s\le B$, use
Proposition~\ref{local:two-atoms} and
discard its terms above the truncation.
The two boundary atoms are reversed;
each new interior atom has root
$a\alpha+b\beta$ with $a,b\ge1$,
and hence has charge at least $s$.
If $s>B$, interchange the atoms
directly: their commutator has charge
at least $s$, so this is the same
operation in the truncated torus.

For $2\le j\le B$, let $I_j$ count
inverted pairs of atom occurrences
whose charges sum to $j$. Let $I_{\rm all}$
count all inverted pairs in the
current finite word. A replacement
with $s\le B$ leaves every $I_j$ for
$j<s$ unchanged and lowers $I_s$
by exactly one. All other old atoms
lie before or after both replaced
positions, so their relative orders
with the two old boundary atoms do
not change. A pair involving a new
interior atom has charge sum greater
than $s$. A swap with $s>B$ leaves
all $I_j$, $j\le B$, unchanged and
lowers $I_{\rm all}$ by one.
Consequently the finite tuple
\[
 (I_2,I_3,\ldots,I_B,I_{\rm all})
\]
strictly decreases lexicographically
at every operation. Lexicographic
order on a finite product of copies
of $\N$ is well-founded, so only
finitely many operations occur.
The resulting word has no adjacent
inversion and is ordered. Every
operation is an identity in the
truncated torus and preserves
nonnegative multiplicities.
\end{proof}

\begin{lemma}[Uniqueness of ray factors]\label{local:ray-uniqueness}
An element with constant term one in
the completed positive torus has at
most one factorization into factors
with constant term one, supported on
individual rays, in a fixed angular
order.
\end{lemma}
\begin{proof}
Induct on the positive charge.
At the coefficient of $X^p$, a
coefficient of that charge in a
ray factor can occur only in the
factor for $\R_{\ge0}p$, and it
occurs with coefficient one.
Every contribution involving two
or more nonconstant terms uses
only smaller positive charges.
After those lower coefficients
have been determined, subtraction
therefore determines the coefficient
of $X^p$ uniquely.
\end{proof}

\section{Admissible lists and positive reordering}\label{sec:admissibility}

\subsection{Energy bounds}

A list of atom occurrences with roots
$p_i\in(C\cap L)\setminus\{0\}$ and
parameters $h_i\in\Z$ is called
\emph{admissible} if, for every $B$,
the parameters with
$\kappa(p_i)\le B$ are bounded above,
and for each integer $J$ only finitely
many such occurrences have $h_i\ge J$.
An occurrence is counted with its
multiplicity. A \emph{positive packet}
on a ray is the product of the atoms
of an admissible list on that ray.
Infinite products are evaluated at bounded root degree,
using the $t^{-1}$-adic topology on each coefficient.

\begin{lemma}\label{local:energy-history}
Fix a charge bound $B$ and let $M_B$
bound $|\Omega(p,q)|$ for positive
roots $p,q$ of charge at most $B$.
An output atom of charge at most
$B$ obtained by finite reordering
has an input-leaf history with at
most $B$ leaves and satisfies
\begin{equation}\label{local:history-bound}
 h_{\rm out}\le\sum_{\text{leaves }i}h_i+M_BB^2.
\end{equation}
If
\[
 K_0=\max\bigl(0,\sup_{\kappa(p_i)\le B}h_i\bigr),
\]
then every active input occurrence
in an output with $h_{\rm out}\ge J$
satisfies
\begin{equation}\label{local:leaf-cutoff}
 h_i\ge J-(B-1)K_0-M_BB^2.
\end{equation}
All these output parameters are
bounded above by $BK_0+M_BB^2$.
\end{lemma}

\begin{proof}
An input occurrence is a one-leaf
history. In a use of
Proposition~\ref{local:two-atoms},
an output with root $a\alpha+b\beta$
has $a$ copies of the history of
the first atom and $b$ copies of
that of the second. All leaf roots
add to the output root. Their
positive integral charges show
that their number is at most $B$.

The extra term in
\eqref{local:energy-two} is
$ab\Omega(\alpha,\beta)$.
Expand it by bilinearity into
pairings of leaves lying in the
two different input groups.
Along the resulting history tree,
a pair of leaf occurrences is
counted at most once. Replacing
each pairing by its absolute
value bounds the total extra
contribution by $M_BB^2$.
This proves \eqref{local:history-bound}.
There are at most $B-1$ other
leaves, each with parameter at
most the nonnegative number
$K_0$. Isolating any chosen
$h_i$ in \eqref{local:history-bound}
gives \eqref{local:leaf-cutoff}.
The upper bound follows by
bounding all leaves by $K_0$.
\end{proof}

\subsection{Auxiliary degrees and compatible atom lists}

Index the input occurrences by a set $I$, write $\varepsilon_i$
for the type of the $i$th occurrence, and attach an independent
central variable $u_i$ to it.
For a finitely supported
$\mathbf d=(d_i)\in\N^{(I)}$, put
\begin{equation}\label{local:quadratic-parity}
 p(\mathbf d)=\sum_i d_ip_i,\qquad
 \varepsilon(\mathbf d)=
 \sum_i\varepsilon_i d_i+
 \sum_{i<j}\Omega(p_i,p_j)d_id_j
 \quad\text{in }\Z/2\Z.
\end{equation}
The order used in the second sum
is immaterial modulo $2$.
Bilinearity gives
\begin{equation}\label{local:polarization}
 \varepsilon(\mathbf d+\mathbf e)
 -\varepsilon(\mathbf d)-\varepsilon(\mathbf e)
   =\Omega(p(\mathbf d),p(\mathbf e))\pmod2.
\end{equation}
Also
$\varepsilon(a\mathbf d)=a\varepsilon(\mathbf d)$
modulo $2$.

\begin{lemma}[Multiplicity compatibility]\label{local:compatibility}
After finite reordering, every output
atom of auxiliary degree $\mathbf d$
has type $\varepsilon(\mathbf d)$.
For each $\mathbf d$ and parameter
$h$, its grouped multiplicity is
independent of the sequence of
adjacent swaps. These multiplicities
are compatible with setting any
subset of the input variables to zero.
\end{lemma}

\begin{proof}
The assertion about type holds for
the input occurrences. Suppose two
atoms of auxiliary degrees
$\mathbf d_A,\mathbf d_B$ are
reordered. Formula
\eqref{local:type-two} gives type
\[
 ab\,\Omega(p(\mathbf d_A),p(\mathbf d_B))
    +a\varepsilon(\mathbf d_A)
    +b\varepsilon(\mathbf d_B).
\]
By \eqref{local:polarization}, this
is $\varepsilon(a\mathbf d_A+
b\mathbf d_B)$. Induction proves
the type assertion throughout the
reordering.

The ordered ray factor is unique
by Lemma~\ref{local:ray-uniqueness},
with the $u_i$ retained. Take its
ordinary logarithm. At auxiliary
degree $\mathbf d$, every term
from a multiple cover of order
$\ell\ge2$ has degree
$\mathbf d/\ell$, and hence smaller
total auxiliary degree. Subtract
these contributions, which are
already determined inductively.
The remainder at $u^{\mathbf d}
X^{p(\mathbf d)}$ is
\begin{equation}\label{local:first-cover}
 \frac{1}{t-t^{-1}}
       \sum_h n_{\mathbf d,h}t^{h+1}.
\end{equation}
There are finitely many summands
at a fixed degree in the reordering
of a finite word. The Laurent
monomials $t^{h+1}$ are linearly
independent over $\Q$, so the
remainder uniquely determines all
$n_{\mathbf d,h}$. The type has
already been fixed by
\eqref{local:quadratic-parity};
thus these numbers determine the
grouped atom list itself.

If an input variable is set to
zero, precisely the output
degrees involving that variable
vanish. The initial product
specializes to the product of
the remaining occurrences, and
ray-factor uniqueness and
\eqref{local:first-cover} show
that every surviving multiplicity
is unchanged.
\end{proof}

\subsection{The local positive reordering theorem}

\begin{theorem}[Positive reordering]\label{local:reordering}
Let $C$ be a pointed rational
two-dimensional cone in a lattice
with integral alternating form $\Omega$.
If its restriction to $\operatorname{span}(C)$ is nonzero,
choose the angular order $\prec$
so that an inverted pair of
distinct rays has positive pairing.
Every finite word of positive
$\mathsf E$ and $\mathsf H$ atoms
with roots in $C$ has, in that
angular order, a factorization
into positive packets.
The same statement holds for
admissible lists of input
occurrences. The resulting
packets are admissible, and at
each bounded charge and each
fixed lower parameter bound
their multiplicities are
determined by finitely many
input occurrences.

When $\Omega$ vanishes on $\operatorname{span}(C)$,
the assertion holds in either
order by commutativity.
\end{theorem}

\begin{proof}
For a finite input word,
Lemma~\ref{local:finite} gives
the factorization at each
charge bound. Retain independent
input variables. The uniqueness
of ray factors and
Lemma~\ref{local:compatibility}
show that the grouped
multiplicities at different
charge bounds agree wherever
both are defined. Their limit
is the required positive
factorization.

For an infinite admissible list,
fix a finitely supported
auxiliary degree $\mathbf d$.
Perform the finite construction
using only the input occurrences
in its support, in their
original order. By
Lemma~\ref{local:compatibility},
adjoining any other input
occurrences does not change
the result at degree
$\mathbf d$. This defines all
output multiplicities
unambiguously.

Fix now a charge bound $B$
and a lower output parameter
bound $J$. By
Lemma~\ref{local:energy-history},
an output of these sizes uses
only inputs satisfying
\eqref{local:leaf-cutoff}.
There are finitely many such
input occurrences by
admissibility. There are
finitely many auxiliary
degrees of charge at most
$B$ supported on that finite
set, and each such degree
has finitely many parameters
and multiplicities.
Consequently only finitely
many output atoms have
charge at most $B$ and
parameter at least $J$.
Their parameters have the
uniform upper bound in
Lemma~\ref{local:energy-history}.
The output list is therefore
admissible.

Coefficientwise convergence follows from the same bounds. At a fixed
root degree, the number of
nonconstant choices from
factors is bounded by that
degree. Quantum multiplication
changes the energy by a bounded
sum of root pairings. Parameters
are bounded above; hence an
arbitrarily negative parameter
cannot contribute to a fixed
energy, because all other
contributions have a fixed
upper bound. Among the finitely
many remaining factors, the
string indices $j$ in
\eqref{local:atoms} are also
bounded at a fixed energy.
Thus every coefficient is a
finite sum of nonnegative
integers, and the series
identities follow by passing
to finite charge and energy
truncations.
\end{proof}

\section{Finite wall systems and positive coefficients}
\label{wall:section}

We use the incoming-coefficient and change-of-root framework of
\cite[Section~4]{OAI26}.

Let $L$ be a lattice with an integral alternating form $\Omega$. Write
$L^\vee=\operatorname{Hom}(L,\Z)$, $L_\R=L\otimes_\Z\R$ and
$L_\R^\vee=\operatorname{Hom}_\R(L_\R,\R)$, and put
$\mathbb K=\Q((t^{-1}))$.  Thus an element of $\mathbb K$ is a
series $\sum_{j\le j_0}a_jt^j$ with rational coefficients and an upper
bound on its exponents.  We write $\N((t^{-1}))$ for the subsemiring
in which every $a_j$ is a nonnegative integer. Multiplication is
$X^aX^b=t^{\Omega(a,b)}X^{a+b}$.  Fix a finite set $C\subset L$ contained
in a lattice basis, and write
\begin{equation}\label{wall:cone}
 C^+=\sum_{c\in C}\N c,\qquad
 \left|\sum_{c\in C}r_c c\right|_C=\sum_{c\in C}r_c,\qquad
 a\le_C b\ \Longleftrightarrow\ b-a\in C^+.
\end{equation}
The nonzero elements of $C^+$ are called roots.
Every interval for $\le_C$ is finite. Our completed modules
consist of series whose support is contained in a finite union of translates
of $C^+$.  Multiplication of two such series is defined coefficientwise:
for a fixed output exponent, only finitely many pairs of exponents from
their prescribed translates can contribute.

Use the atoms \eqref{local:atoms} with roots in $C^+\setminus\{0\}$.
Admissibility is measured by the charge $|a|_C$.
Theorem~\ref{local:reordering} applies after restriction to the
two-dimensional normal planes used below.
Products are interpreted at bounded root degree and coefficientwise
in $t^{-1}$.

We may enlarge $L$ to $L\oplus L^\vee$, with form
\[
 \Omega((a,f),(b,g))=\Omega(a,b)+f(b)-g(a).
\]
Pairing with all $(0,g)$ forces $a=0$ for a vector $(a,f)$ in the
radical; pairing then with all $(b,0)$ forces $f=0$.
Thus the form is nondegenerate, and its restriction to $L$ is the given form.
When the original form is degenerate, we perform the wall construction
in this extension. Wall factors have exponents in $C^+$, so a section
starting in the original lattice stays there. Pairings between original
exponents are unchanged, and all resulting identities restrict to the
original torus. In this construction we continue to write $L$ and
$\Omega$ for the enlarged lattice and form when the extension is used.
Set
\begin{equation}\label{wall:V}
 V(a)=\Omega(-,a)\in L_\R^\vee,
 \qquad D_p=\mathsf E_{p,-1}
       =\prod_{j\ge0}(1+t^{-1-2j}X^p).
\end{equation}

\subsection{The total element and its incoming prescription}

The group of units with positive root support is
\[
 G_C=1+\prod_{0\ne r\in C^+}\mathbb K X^r.
\]
Inversion, logarithms and exponentials are well-defined in root degree.
For $h\in L_\R^\vee$, let $G_{C,+}(h)$, $G_{C,0}(h)$ and
$G_{C,-}(h)$ be the subgroups supported respectively on roots with
positive, zero and negative $h$-value.

\begin{lemma}[Three-factor decomposition]\label{wall:factorization}
Every $g\in G_C$ has a unique factorization
\begin{equation}\label{wall:three-factors}
 g=g_+(h)g_0(h)g_-(h),\qquad g_\sigma(h)\in G_{C,\sigma}(h).
\end{equation}
At any bounded root degree the factors are constant on the cells of a
finite hyperplane arrangement.  On perturbing $h$, they are refined by
factoring the middle element according to the perturbation.
\end{lemma}

\begin{proof}
Suppose the coefficients of all three factors below degree $d$ are known.
For a root $r$ of degree $d$, precisely one of the three factors may contain
$X^r$.  Its unknown coefficient occurs in the product with coefficient
one; all other contributions use smaller positive roots.  Subtracting
these known contributions determines it.  Induction proves existence and
uniqueness.  There are finitely many roots of degree at most $d$; their
hyperplanes therefore give the stated finite arrangement.  Near a fixed
$h$, strict signs do not change at that order.  Factoring its middle
element by the new signs and invoking uniqueness proves refinement.
\end{proof}

At a fixed root order, a \emph{chamber} is a connected component of
the complement of the relevant hyperplanes. A \emph{wall} is a
codimension-one cell on which the middle factor is nonidentity, and a
\emph{joint} lies on the intersection of at least two independent
wall hyperplanes. We write $\Ad(u)(f)=ufu^{-1}$ for conjugation.
The all-positive and all-negative chambers are given respectively by
$h(c)>0$ and $h(c)<0$ for every $c\in C$.

Write $r^\perp=\{h\in L_\R^\vee:h(r)=0\}$. At a generic point of
$r^\perp$, the middle factor is supported on the
positive ray through $r$.  We regard it as the wall element there.  A
crossing from positive to negative evaluation applies $\Ad(g_0)$, and a
crossing in the other direction applies its inverse.  Earlier crossing
elements occur on the right in an ordered product.  If $I$ and $II$ are
the chambers before and after a positive-to-negative crossing, refinement
gives
\[
 g_-(II)=g_0g_-(I).
\]
Thus transport from an all-positive chamber to $h$ is $\Ad(g_-(h))$.
It depends only on the endpoint.  If the value $F_-$ is specified in the
all-negative chamber, its transported value is consequently
\begin{equation}\label{wall:section-value}
 F(h)=\Ad(g_-(h)g^{-1})F_-.
\end{equation}
All these statements are interpreted at the finite root order needed for
a requested coefficient.

Conversely, a consistent system of wall elements with this positive
support comes from a total element.  Take its ordered product $g$ from an
all-positive to an all-negative chamber.  At the chosen finite order,
join an all-positive point to a generic wall point $h_0$, and $h_0$ to an
all-negative point, by generic straight segments.  Replace their common
endpoint by a short transverse crossing of the wall.  The first segment
crosses only roots negative at $h_0$, the short crossing contributes the
wall element, and the last segment crosses only roots positive at $h_0$.
Its product is a
factorization of the form \eqref{wall:three-factors}.  Uniqueness identifies
its middle factor with the prescribed wall element.

For every $0\ne r\in C^+$, prescribe
\begin{equation}\label{wall:incoming-prescription}
 [X^r]\log g_0(V(r))=
 \begin{cases}
 [X^r]\log D_p,&r=jp,\ p\in C,\ j\ge1,\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
These equations also have a unique solution.  Indeed, in
$\log g=\sum_r\ell_rX^r$, the coefficient $\ell_r$ contributes linearly
with coefficient one to the middle logarithm at $V(r)$, because
$V(r)(r)=0$.  All its other contributions involve roots of smaller
degree.  The equations therefore determine the $\ell_r$ successively.

The incoming end of the ray $r$ is the positive $V(r)$ direction.
On the subalgebra supported in $\ker V(r)$ the
functional $\tau_r(B)=[X^r]B$ is a trace.  In fact, if $a+b=r$ and
$\Omega(a,r)=0$, then $\Omega(a,b)=0$, so the two orders of multiplication
have the same $X^r$-coefficient. For positive units $U,W$ in this subalgebra,
\begin{equation}\label{wall:trace-log}
 \tau_r\log(UW)=\tau_r\log U+\tau_r\log W.
\end{equation}
To prove this, introduce a central variable $z$ by replacing $X^a$ with
$z^{|a|_C}X^a$. At each fixed root order, expansion of $\log(1+A)$
and cyclicity combine the differentiated terms of each power of $A$:
\[
 \tau_r\frac{d}{dz}\log U(z)
 =\tau_r\bigl(U'(z)U(z)^{-1}\bigr).
\]
The product rule and cyclicity then give
\[
 \tau_r\bigl((UW)'(UW)^{-1}\bigr)
 =\tau_r(U'U^{-1})+\tau_r(W'W^{-1}).
\]
The logarithms have zero constant term in $z$. Integrating and setting
$z=1$ proves \eqref{wall:trace-log} coefficientwise in root degree.
Apply this to a small generic perturbation of $V(r)$ within $r^\perp$.
In the refined factorization, a strictly positive or strictly negative
factor cannot contain $X^r$ in its logarithm.  Hence the middle factor
retains its prescribed coefficient.  Repeating this for every positive
multiple on the ray shows that its incoming wall element is $D_p$ on a
simple ray and the identity on every other ray.

\subsection{Positive crossing formulas}

\begin{lemma}[Positive crossing]\label{wall:positive-crossing}
Let $U_{a,k}$ be either $\mathsf E_{a,k}$ or $\mathsf H_{a,k}$, and let
$b=\Omega(a,m)\in\Z$.  If $b\ne0$, the coefficients of
$\Ad(U_{a,k})^{\sgn b}X^m$ are nonnegative.  Its coefficient at $X^m$ is
one.  In centered notation its factors have slots of energies
\begin{equation}\label{wall:slots}
 k-|b|+2h,\qquad 1\le h\le |b|.
\end{equation}
An $E$-slot can be chosen at most once; an $H$-slot can be chosen any
nonnegative number of times.  If $b=0$, the adjoint action is the identity.
For the simple unit, more precisely,
\begin{equation}\label{wall:simple-crossing}
 \Ad(D_p)^{\sgn\Omega(p,m)}X^m
 =\sum_{j=0}^{q}
 e_j(t^{1-q},t^{3-q},\ldots,t^{q-1})X^{m+jp},
 \qquad q=|\Omega(p,m)|.
\end{equation}
Here $e_j$ denotes the elementary symmetric polynomial of degree $j$,
with $e_0=1$.
\end{lemma}

\begin{proof}
Write $U_{a,k}(Z)=\prod_{j\ge0}f(t^{k-2j}Z)$, where
$f(Z)=1+Z$ or $f(Z)=(1-Z)^{-1}$.  The commutation relation gives
\begin{equation}\label{wall:unit-ratio}
 \Ad(U_{a,k})X^m
 =X^m\frac{U_{a,k}(t^{2b}X^a)}{U_{a,k}(X^a)}.
\end{equation}
For $b>0$ the quotient is
$\prod_{h=1}^{b}f(t^{k+2h}X^a)$.  For $b<0$, its reciprocal is
$\prod_{h=b+1}^{0}f(t^{k+2h}X^a)$.  Multiplying a selected copy of
$X^a$ on the right of $X^m$ contributes the centering factor $t^{-b}$.
In either case this gives exactly the list \eqref{wall:slots}, up to its
order.  All coefficients are nonnegative, and the constant selection
has coefficient one.  Taking $k=-1$ and $f(Z)=1+Z$ gives
\eqref{wall:simple-crossing}.  In particular, pairing one gives precisely
$X^m+X^{m+p}$.
\end{proof}

\begin{theorem}[Positive wall elements]\label{wall:wall-positive}
At every generic point of a wall, and to every specified root order,
its element is an admissible product of $E/H$ atoms on that ray with
nonnegative integral multiplicities.  A monomial crossing in the direction
$-V(m)$ has coefficients in $\N((t^{-1}))$.
\end{theorem}

\begin{proof}
Fix a degree bound $d$ and proceed by induction in $d$.  For a ray
$\R_{>0}r$, follow a generic line in $r^\perp$ parallel to $V(r)$ from its
incoming end to the desired cell.  At this finite order it meets finitely
many joints. If $s$ is not proportional to $r$ and $\Omega(s,r)=0$,
then $s^\perp$ is parallel to that line
and can be avoided by its offset.  The offset also avoids intersections
of three independent normals.  Every joint where the factor changes is
therefore governed by a two-dimensional normal plane on which $\Omega$
is nonzero.

Order its positive rays so that the pairing of an earlier ray with a
later ray is positive.  At the incoming direction $V(a)$ of one of these
rays, earlier normals evaluate positively and later ones negatively.
Refinement in Lemma~\ref{wall:factorization} consequently identifies the
incoming local product with the product in this order, and the outgoing
factors with its factorization in reverse order.  The monoid obtained by
intersecting this plane with $C^+$ is pointed, with positive integral
charge $a\mapsto|a|_C$ and finitely many roots of bounded charge.
Theorem~\ref{local:reordering} applies.

At degree $d$, the factor on the ray being followed is known on the
preceding segment, and other rays are needed only through degree $d-1$.
A degree-$d$ term contributes at that degree only linearly, on its own
ray; every interaction with another positive root has larger degree.
Choose any admissible extensions of
the known factorizations, apply positive reordering, and use uniqueness
of the truncated ray factorization.  This determines the required factor
through degree $d$.  Starting with the incoming factors supplied by
\eqref{wall:incoming-prescription} proves the assertion successively along
the line.

For a crossing in direction $-V(m)$, positive pairing with its positive
normal gives a positive-to-negative crossing and hence an adjoint;
negative pairing gives an inverse adjoint.  Every unit argument is a
positive multiple of that normal, so Lemma~\ref{wall:positive-crossing}
proves nonnegativity.  At bounded root degree, only a bounded number of
nonconstant copies can be selected, and their interaction pairings are
bounded.  The admissible unit parameters have a common upper bound.
For a fixed output energy, none of the selected parameters can tend to
$-\infty$, since the remaining bounded number of parameters and pairing
shifts cannot compensate for it.  Admissibility then leaves only finitely
many occurrences; their string indices are bounded as well.  Thus every
energy coefficient is a finite nonnegative integer, and the upper energy
is bounded.  This is precisely membership in $\N((t^{-1}))$.
\end{proof}

\subsection{Incoming coefficients and a decreasing recursion}

A \emph{section} is a family of chamber values related by the consistent
wall operations. Transporting a value supported in a finite union
$U=\bigcup_{j=1}^s(m_j+C^+)$ defines a section.
Transport and inverse transport add only
positive roots, so every chamber value retains this support bound.
For $w\in L$, define
\begin{equation}\label{wall:incoming-coordinate}
 A_w(F)=[X^w]F(V(w)+\epsilon),
\end{equation}
where $\epsilon\in L_\R^\vee$ is a sufficiently small generic
perturbation in the finite arrangement needed for this coefficient.
The coefficient is independent of this choice: a separating wall has
normal $a$ with $\Omega(a,w)=0$,
and every potential predecessor $w-ja$ also pairs to zero with $a$.
Its wall action therefore fixes all monomials that could contribute to
$X^w$.

At the needed finite order, choose $h$ in the target chamber so that
the line $h+sV(w)$ avoids every joint. Such a choice exists because
the forbidden points lie in finitely many proper linear subspaces.
Follow the line from large $s$ down to zero. Write its successive crossing
maps as $W_i:I_i\longrightarrow I_{i+1}$ and let $a_i$ be the primitive
positive normal of the $i$th wall.  Put
\[
 J_i(u,j)=[X^{u+ja_i}]W_i(X^u).
\]
The initial coefficient on this path is $A_w(F)$.  Every crossing has
the direction of $-V(w)$; also
$\Omega(a_i,w-ja_i)=\Omega(a_i,w)$.  The preceding theorem gives
$J_i(w-ja_i,j)\in\N((t^{-1}))$, with $J_i(u,0)=1$.
Subtracting successive $X^w$-coefficients and telescoping gives
\begin{equation}\label{wall:positive-recursion}
 [X^w]F(h)=A_w(F)+
 \sum_i\ \sum_{\substack{j>0\\w-ja_i\in U}}
 J_i(w-ja_i,j)[X^{w-ja_i}]F(I_i).
\end{equation}
The inner exponents lie in the finite set $U\cap(w-C^+)$.  Only finitely
many roots can join two members of this set, so the outer sum is finite
as well.

\begin{theorem}[Propagation of incoming coefficients]\label{wall:incoming-positive}
If all incoming coefficients of a section belong to $\N((t^{-1}))$,
then every coefficient of every chamber value belongs to
$\N((t^{-1}))$.
\end{theorem}

\begin{proof}
For a target $w$, induct on the finite partially ordered set
$U\cap(w-C^+)$, simultaneously in all chambers.  In
\eqref{wall:positive-recursion}, every predecessor is strictly smaller than
the target.  The incoming term is nonnegative by assumption, and all
other terms are products of a nonnegative jump coefficient with a
coefficient already treated by the induction.  The finiteness and energy
bounds established above justify the sums and products in $\mathbb K$.
\end{proof}

\section{Change of roots and equality of Laurent coefficients}
\label{transport:mutation-section}

Fix $p\in C$ and put
\begin{equation}\label{transport:mutated-roots}
 \begin{split}
 \alpha_c&=\Omega(p,c),\qquad
 c'=c+[-\alpha_c]_+p\quad(c\ne p),\\
 C'&=\{-p\}\cup\{c':c\in C\setminus\{p\}\}.
 \end{split}
\end{equation}
The roots $C'$ are again part of a lattice basis.  The symplectic shear
and its action on covectors are
\begin{equation}\label{transport:shear}
 S(w)=w-\Omega(p,w)p,\qquad S^\vee h=h\circ S^{-1}.
\end{equation}
Indeed, expanding $\Omega(Sa,Sb)$ makes the two cross terms cancel.
Since $\Omega(p,S(w))=\Omega(p,w)$, the inverse is
$S^{-1}(w)=w+\Omega(p,w)p$.
Let $L_+=\id$, $L_-=S$, and define the piecewise linear covector map
\begin{equation}\label{transport:covector-change}
 T(h)=
 \begin{cases}h,&h(p)\ge0,\\S^\vee h,&h(p)\le0.
 \end{cases}
\end{equation}
The two definitions agree on $p^\perp$.

\subsection{A uniform bound along the mutation direction}

Write a non-pure positive root uniquely as
\[
 r=kp+u,\qquad
 u=\sum_{c\ne p}u_c c\ne0,\qquad k,u_c\in\N,
\]
and set $|u|=\sum_{c\ne p}u_c$.  For $\sigma\in\{+1,-1\}$ define
\begin{equation}\label{transport:M-bound}
 M_\sigma(u)=\sum_{c\ne p}[-\sigma\alpha_c]_+u_c.
\end{equation}

\begin{lemma}[Finite mutation fibers]\label{transport:fiber}
On the open side $\sgn h(p)=\sigma$, every non-pure root $kp+u$ in
the support of a wall element or its logarithm satisfies
\begin{equation}\label{transport:fiber-inequality}
 0\le k\le M_\sigma(u).
\end{equation}
The pure wall on $p^\perp$ has element $D_p$ wherever no other wall
direction is present.
\end{lemma}

\begin{proof}
Projection onto the face $\N p$ is an algebra homomorphism: a sum
involving a nonzero non-$p$ component cannot be pure.  At $p^\perp$,
the pure part of the middle factor is therefore the pure part of the
total element.  The incoming prescription identifies it with $D_p$.

We induct on $|u|$. For each fixed $k$, work in a finite full-root
truncation containing $kp+u$; the bound below is independent of that
truncation.
Let $b=\Omega(p,u)$.  If $b\ne0$, call the side
$\sigma=\sgn b$ upstream.  The path in $(kp+u)^\perp$ from its incoming
end to a point on that side stays off the pure cut, since its forward
tail has evaluation $h(p)+sb$ on $p$.  If $b=0$, the path is parallel
to the cut and the same reasoning applies on either side.  At the
incoming end, the only nonidentity data are simple, and their non-pure
roots have $k=0$.

At a joint away from the cut, all normals have positive non-$p$ degree.
A new nonlinear term of non-$p$ degree $|u|$ uses only terms of strictly
smaller non-$p$ degree.  A term of the current degree can enter linearly
only on its own ray and is carried from the preceding segment.
By induction all smaller terms have the stated bound.  Since
$M_\sigma$ is additive, the support set
\[
 \{kp+u:0\le k\le M_\sigma(u)\}
\]
is closed under addition.  The coefficient recursion for ray
factorization therefore preserves it.  This proves the upstream bound
for each fixed $k$, through finitely many joints at the necessary full
order.  Its numerical bound is independent of that order.  We may now
conclude that the entire upstream $p$-fiber is finite.

For $b\ne0$, continue across a generic joint on $p^\perp\cap u^\perp$.
In its two-dimensional normal plane, the non-pure projections are
positive multiples of the same ray modulo $p$.  Their pairings with
$p$ all have sign $\sigma$.  The upstream bounds already proved allow
this genericity to be imposed in a finite full-root arrangement for all
non-$p$ degrees currently needed.  Separate the pure factor from the
incoming product.  For $\sigma=+1$ it is first, so passage across it
conjugates the non-pure product by $D_p$; for $\sigma=-1$ it is last,
so conjugation is by $D_p^{-1}$.

Formula~\eqref{wall:simple-crossing} adds between zero and
$|\Omega(p,w)|$ copies of $p$ to a monomial with non-$p$ part $w$.
On the projected ray under consideration,
\[
 M_{-\sigma}(w)=M_\sigma(w)+|\Omega(p,w)|.
\]
The conjugated product thus satisfies the downstream bound.
Refactorization preserves that additive support set: for a first
putative exponent outside it, the product coefficient is zero and all
subtracted terms are sums of already allowed exponents, so its factor
coefficient must also be zero. At the current non-$p$ degree, the cut
calculation uses smaller degrees and current upstream coefficients.
Subsequent off-cut joints use the same smaller-degree induction.
Finally, logarithms and exponentials preserve
an additive positive support set, proving both assertions about support.
\end{proof}

In particular, non-cut wall elements have constant term one in non-$p$
degree, and their inverses have finite $p$-fibers too.  The same is true
after either shear, with finite Laurent fibers.
Furthermore,
\begin{equation}\label{transport:pushed-support}
 L_\sigma(kp+u)=\sum_{c\ne p}u_c c'
                    +(M_\sigma(u)-k)(-p).
\end{equation}
For $\sigma=+1$ this follows by substituting the definitions of $c'$;
for $\sigma=-1$ use
$M_+(u)+\Omega(p,u)=M_-(u)$.  Thus supported roots map into $C'^+$.
Put
\[
 B=\max\bigl(\{0\}\cup\{|\alpha_c|:c\ne p\}\bigr).
\]
If a pushed root has new degree at most $d$, then $|u|\le d$ and
$k\le B|u|$, so its old degree is at most $(B+1)d$.  Every bounded
new-order operation is consequently determined by finite old-order data.

\subsection{Comparison in a common rational ring}

\begin{theorem}[Mutation covariance]\label{transport:mutation}
The covector map \eqref{transport:covector-change}, with exponent map $L_\sigma$
on the open side of sign $\sigma$, carries the wall system for $C$ to
that for $C'$, after replacing the pure wall by $D_{-p}$.

Let $F$ and $F'$ be sections specified by finite Laurent polynomials in
the respective all-negative chambers.  Suppose their initial values
satisfy the rational identity
\begin{equation}\label{transport:initial-identity}
 F_-=\Ad(D_p)F'_-.
\end{equation}
Their actual transported coefficients satisfy
\begin{equation}\label{transport:section-mutation}
 F'(T(h))=L_\sigma F(h),\qquad \sigma=\sgn h(p),
\end{equation}
where the equality is taken in each finite Laurent $p$-fiber.  In particular,
\begin{equation}\label{transport:incoming-mutation}
 A_w(F)=A_{\mu_p(w)}(F'),\qquad
 \mu_p(w)=w+[-\Omega(p,w)]_+p,
\end{equation}
and $\mu_p$ is a bijection of $L$.
\end{theorem}

\begin{proof}
First we prove the identity at the pure cut:
\begin{equation}\label{transport:pure-cut}
 S\circ\Ad(D_p)=\Ad(D_{-p})^{-1}.
\end{equation}
For $q=\Omega(p,m)\ge0$, put
$b_{q,j}=e_j(t^{1-q},t^{3-q},\ldots,t^{q-1})$.
The letters are invariant under inversion and have product one, giving
$b_{q,j}=b_{q,q-j}$. Formula~\eqref{wall:simple-crossing}, followed by
$S$, sends $X^m$ to
$\sum_{j=0}^q b_{q,j}X^{m-(q-j)p}$.
This equals $\Ad(D_{-p})^{-1}X^m$.  For negative pairing, apply the
proved equality to $X^{-m}$ and take inverses.  Both sides act by
algebra homomorphisms on rational monomial expressions, so
\eqref{transport:pure-cut} follows.

Set $Z=X^p$ and choose a lattice complement
$L=\Z p\oplus L_0$ containing $C\setminus\{p\}$.
Allow coefficients in $\mathbb K(Z)$ on the monomials $X^\ell$, $\ell\in L_0$,
and complete only in the free positive monoid generated by the images
of $C\setminus\{p\}$.  Section values may be supported in finitely many
translates of this monoid.  The multiplication rule, in addition to the
centered torus multiplication, is
\begin{equation}\label{transport:rational-ring}
 X^\ell f(Z)=f(t^{-2\Omega(p,\ell)}Z)X^\ell.
\end{equation}
Every specified non-$p$ coefficient is therefore a rational function
of $Z$, and its products use finitely many decompositions of that
non-$p$ exponent.

Lemma~\ref{transport:fiber} places each non-cut wall element and its inverse
in this ring, with finite Laurent support in $Z$ at every non-$p$
degree.  Pure conjugation fixes $Z$ and multiplies each $X^\ell$ by
a rational function of $Z$, by \eqref{wall:unit-ratio}.  The shear is
the identity modulo $p$.  Hence all operations in the comparison act
on the same ring.

Old consistency holds there as well.  The expansion map
$\mathbb K(Z)\hookrightarrow\mathbb K((Z))$ at zero is injective.  On a monomial,
the expansion of an old crossing agrees with its action in the old
positive completion.  At bounded non-$p$ degree, the non-cut operations
are determined by finitely many old roots, by the fiber bound.  To
compare a further coefficient in $Z$, choose the additional finite
full-root order needed for it.  Old path independence applies at that
order.  Thus a difference of two rational path operations has zero
expansion at zero in every non-$p$ coefficient, and injectivity makes
the difference zero in the common ring. The path maps are continuous
algebra homomorphisms; their equality on monomials extends through the
localization and then the non-$p$ completion.

Push the non-cut elements by $L_\sigma$ and insert $D_{-p}$ on the pure
cut.  Equation~\eqref{transport:pushed-support} and the following degree bound
place them in the new completion, with finite data at every new order.
In a loop, the linear identifications on successive open sides cancel;
at a cut crossing the remaining discrepancy is precisely corrected by
\eqref{transport:pure-cut}.  The pushed actions are therefore consistent in
the common rational ring.  Expansion at $Z^{-1}=0$ gives the new-cone
actions.  Indeed, replacing $c$ by $c'$ changes a fixed projected
coefficient only by a Laurent monomial in $Z$ and a power of $t$, and
\eqref{transport:pushed-support} ensures that every increment is new-cone
positive.  The finite-order bound makes this expansion legitimate.
Consistency of actions implies consistency of elements after the
nondegenerate enlargement: if a logarithm has a first nonzero term
$\lambda X^r$, choose $m$ with $\Omega(r,m)\ne0$; its commutator with
$X^m$ is nonzero at that first degree.

We next identify the incoming prescription.  A symplectic map $A$
satisfies $V(Ar)=A^\vee V(r)$.  Thus, on an eventual open side, the
incoming direction of a pushed ray is the image of its old incoming
direction.  For a simple root $c\ne p$, the relevant side has sign
$\alpha_c$, and its image is exactly
$c+[-\alpha_c]_+p=c'$; its unit becomes $D_{c'}$.  Other non-pure
incoming logarithmic coefficients are zero.  If the incoming direction
is parallel to the cut, its exponent pairs to zero with $p$, and both
linear pieces agree there.  Either generic offset gives the same
coefficient by \eqref{wall:trace-log}.  A portion with no old wall
preimage has identity element.  The remaining pure incoming element
is $D_{-p}$.  The uniqueness of \eqref{wall:incoming-prescription}
identifies the pushed system with the system for $C'$.

Choose a point on the cut with $h(c)<-1$ for every $c\ne p$, and
take $h(p)$ small on either side, with $|h(p)|<(B+1)^{-1}$.
Such covectors exist since $C$ is part of a basis.  For every non-pure
supported root,
\[
 h(kp+u)\le B|u|\,|h(p)|-|u|<0.
\]
The short crossing between these points meets only the pure wall.
The negative side is in the old all-negative chamber, and the positive
side is in the new all-negative chamber, since $h(-p)<0$ and
\[
 h(c')=h(c)+[-\alpha_c]_+h(p)<-1+\frac{B}{B+1}<0.
\]
On the positive side the old section takes the value
$\Ad(D_p)^{-1}F_-=F'_-$, a finite Laurent polynomial by hypothesis.
On the negative side the pushed old value is $SF_-$, while
\eqref{transport:pure-cut} and \eqref{transport:initial-identity} give
\[
 SF_-=\Ad(D_{-p})^{-1}F'_-.
\]
This value is also finite.

To reach any other chamber on one open side, transport entirely within
that half-space.  Only non-cut walls are crossed.  Their elements and
inverses have finite Laurent $p$-fibers.  For a fixed non-$p$ root-degree
bound $N$, Lemma~\ref{transport:fiber} leaves only roots of old degree at most
$(B+1)N$.  Thus a specified non-$p$ coefficient requires only finitely
many decompositions and crossings.
Starting from either of the finite values just obtained therefore
preserves finite Laurent support in each fiber.  Applying $L_\sigma$
preserves it as well.  Each compared fiber is the same finite Laurent
polynomial, so its actual coefficients agree independently of whether
we expand at zero or infinity.

Finally, $V(w)$ lies on the side of sign $\Omega(p,w)$.  For positive
pairing the exponent map is the identity, and for negative pairing it
is $S(w)=w-\Omega(p,w)p$.  For zero pairing both pieces fix $w$, and
incoming coefficients are independent of the generic offset.
This proves \eqref{transport:incoming-mutation}.  Its label map preserves
$\Omega(p,w)$, and hence its inverse subtracts
$[-\Omega(p,w)]_+p$.  It is a bijection.
\end{proof}

\subsection{A monomial with one incoming coefficient}

\begin{lemma}[A single incoming coefficient]\label{transport:singleton}
Suppose $\Omega(c,m)\le0$ for every $c\in C$.  The section whose
all-negative value is $X^m$ satisfies
\begin{equation}\label{transport:singleton-formula}
 A_w(F)=\begin{cases}1,&w=m,\\0,&w\ne m.\end{cases}
\end{equation}
\end{lemma}

\begin{proof}
Every wall action and its inverse add only positive roots.  Thus the
support is contained in $m+C^+$, and the coefficient at $X^m$ is one
in every chamber.  Consider $w=m+r$ with $0\ne r\in C^+$.
In the finite truncation needed for this coefficient, start from a
generic all-negative point $h_-$ and follow $h_-+sV(w)$ for $s\ge0$.
At every crossed wall its positive normal $a$ satisfies
$\Omega(a,w)>0$: its evaluation starts negative and increases to zero.
Any nonidentity contribution from $X^m$ to $X^w$ would therefore give
\[
 r=\sum_j q_ja_j,\qquad q_j>0,\qquad \Omega(a_j,w)>0,
\]
so $\Omega(r,w)>0$. Since $\Omega$ is alternating, the hypothesis gives
\[
 \Omega(r,w)=\Omega(r,m+r)=\Omega(r,m)\le0.
\]
No such contribution exists.  At the far end the target coefficient
is the incoming coefficient, proving \eqref{transport:singleton-formula}.
\end{proof}

\section{Compatible quantum seeds}\label{seed:section}

For the seed data of Theorem~\ref{thm:main}, adjoin central coefficients
so that the exchange-root lattice is an integral direct summand.

\subsection{Central coefficients and an integral root model}

For the moment suppose that all current mutable vertices have the same
compatibility constant $d$. This includes a single mutable component
with the other components held fixed and regarded as frozen. Add $n$ frozen variables
$Y_1,\ldots,Y_n$ which commute with every original variable and with
each other. On $\widehat L=\Z^m\oplus\Z^n$ put
\begin{equation}\label{seed:central-extension}
 \widehat B=\begin{pmatrix}\widetilde B\\ I_n\end{pmatrix},
 \qquad
 \widehat\Lambda=\begin{pmatrix}\Lambda&0\\0&0\end{pmatrix},
 \qquad p_i=-\widehat b_i.
\end{equation}
Thus $p_i=(-\widetilde b_i,-e_i)$, where the second coordinate is in
the new frozen lattice. The extended pair is compatible with the same
$d$. The original coordinate basis together with $p_1,\ldots,p_n$ is
a basis of $\widehat L$: the change-of-basis matrix has diagonal blocks
$I_m,-I_n$. In particular
\[
 \mathsf N=\bigoplus_{i=1}^n\Z p_i
\]
is a direct summand. All subsequent root mutations are integral basis
changes within this same lattice $\mathsf N$.

Let $\Pi:\Z^m\longrightarrow\Z^n$ be the projection to the mutable
coordinates. Define the integral alternating form
\begin{equation}\label{seed:integral-model}
 \Omega_0=
 \begin{pmatrix}0&-\Pi^T\\ \Pi&-B\end{pmatrix}
 \quad\text{on }\widehat L.
\end{equation}
For an ambient vector $a=(a^{\rm old},a^Y)$, compatibility and
skew-symmetry of $B$ give
\begin{equation}\label{seed:root-pairings}
 \begin{aligned}
 \widehat\Lambda(p_i,a)&=-d\,a^{\rm old}_i,
 &\widehat\Lambda(p_i,p_j)&=d b_{ij},\\
 \Omega_0(p_i,a)&=-a^{\rm old}_i,
 &\Omega_0(p_i,p_j)&=b_{ij}.
 \end{aligned}
\end{equation}
Indeed,
$p_i^T\Omega_0=(-e_i^T\Pi,
\widetilde b_i^T\Pi^T+e_i^TB)$, and the second block is zero because
the transpose of column $i$ of $B$ is the negative of its row $i$.
Consequently
\begin{equation}\label{seed:radical}
 (\widehat\Lambda-d\Omega_0)(r,a)=0
 \qquad(r\in\mathsf N, a\in\widehat L).
\end{equation}

\begin{lemma}[Comparison of root actions]\label{seed:root-bimodule}
Set $t=v^d$ and extend scalars from $\Q((t^{-1}))$ to
$\mathbb K_v=\Q((v^{-1}))$. Matching centered monomials by their
labels intertwines left and right multiplication by every root series,
and hence every root-wall conjugation, between the model with form
$\Omega_0$ and the actual model with form $\widehat\Lambda$.
It also intertwines the rational pure-wall operations used in
Theorem~\ref{transport:mutation}.
\end{lemma}

\begin{proof}
For $r\in\mathsf N$ and $a\in\widehat L$, equation
\eqref{seed:radical} gives
\[
 t^{\Omega_0(r,a)}=v^{\widehat\Lambda(r,a)},
 \qquad
 t^{\Omega_0(a,r)}=v^{\widehat\Lambda(a,r)}.
\]
Thus the label matching is an isomorphism of bimodules for the two
identified root subalgebras, on each coset of $\mathsf N$. It
intertwines finite products and all coefficientwise root multiplication,
inverses of root units and conjugations in the positive root completion.
The field $\mathbb K_v$ contains the
coefficients of every actual BZ Laurent expression.
After $t=v^d$, the positive crossing formulas and
\eqref{wall:positive-recursion} preserve $\N((v^{-1}))$.

For the rational operation at a simple root $p$, choose
$\widehat L=\Z p\oplus L'$; this is possible because $p$ is a member
of a basis of the direct summand $\mathsf N$. Write $Z=X^p$.
Localizing the nonzero elements of $\mathbb K_v[Z^{\pm1}]$ gives a
module with summands $\mathbb K_v(Z)X^\ell$, $\ell\in L'$. The
commutation rule in both models is
\[
 ZX^\ell
 =v^{2\widehat\Lambda(p,\ell)}X^\ell Z
 =t^{2\Omega_0(p,\ell)}X^\ell Z.
\]
The localization is legitimate: conjugating a nonzero Laurent
polynomial in $Z$ by any monomial scales $Z$ by a nonzero scalar and
therefore preserves the multiplicative set. For a finite sum of
monomials, the product of the finitely many scaled denominators gives
a common left or right denominator, proving the Ore condition.
Multiplication by a root
monomial is likewise intertwined after this localization. The pure
adjoint and its inverse send each monomial to a rational function of
$Z$ times that monomial, by the finite-ratio calculation in
Lemma~\ref{wall:positive-crossing}. Their formulas consequently agree
under the label matching. The same comparison applies after completion
in the remaining positive root directions.
\end{proof}

The wall identities for $\Omega_0$ restrict to $\widehat L$ from the
nondegenerate enlargement of Section~\ref{wall:section}. We then apply
this root bimodule map and specialize in the actual central torus
\eqref{seed:central-extension}.

\subsection{The exact exchange relation}

At the initial extended seed, set $Ee_k=-e_k+[\widehat b_k]_+$ and
$Ee_j=e_j$ for $j\ne k$. Thus $E^2=1$. If $g=Ee_k$, then
$\Omega_0(p_k,g)=1$ and $\Omega_0(p_k,Ee_j)=0$ for $j\ne k$.
The simple wall $D_{p_k}=\mathsf E_{p_k,-1}$ therefore satisfies
\begin{equation}\label{seed:exchange-adjoint}
 \begin{split}
 \Ad(D_{p_k})X^g
 &=X^g+X^{g+p_k}\\
 &=X^{-e_k+[\widehat b_k]_+}
       +X^{-e_k+[-\widehat b_k]_+}.
 \end{split}
\end{equation}
Both coefficients are exactly one. In the uncentered ratio the single
factor has coefficient $t$; multiplication of $X^g$ by $X^{p_k}$
has coefficient $t^{-1}$, so these powers cancel. All other coordinate
generators are fixed by this adjoint. In the actual extended torus,
Lemma~\ref{seed:root-bimodule} proves the identical assertion after
$t=v^d$. Since the new generators have form $E^T\widehat\Lambda E$,
the identity extends from coordinate generators to every centered
monomial, including those with negative exponents.

Let $E_0$ be the $n\times n$ mutable block of $E$. Matrix mutation is
\begin{equation}\label{seed:matrix-factorization}
 \widehat B'=E\widehat B E_0^T,
 \qquad \widehat\Lambda'=E^T\widehat\Lambda E.
\end{equation}
For $i,j\ne k$, the $(i,j)$ entry of the first product is
\[
 \widehat b_{ij}+[\widehat b_{ik}]_+\widehat b_{kj}
       +\widehat b_{ik}[-\widehat b_{kj}]_+,
\]
which is the exchange-matrix mutation rule; entries in row or column
$k$ change sign.
Identifying the new exponent lattice with the old one by $E$, its
negative exchange columns become
\begin{equation}\label{seed:root-mutation}
 -E\widehat b'_k=-p_k,
 \qquad
 -E\widehat b'_j=p_j+[-b_{kj}]_+p_k\quad(j\ne k).
\end{equation}
This is the root change in Theorem~\ref{transport:mutation}, since
$\Omega_0(p_k,p_j)=b_{kj}$, and is an integral basis change in
$\mathsf N$.

Let $\Pi_0:\widehat L\longrightarrow\Z^n$ be the
mutable-coordinate projection. Since $\Pi_0E=E_0\Pi_0$ and $E_0^2=1$,
\begin{equation}\label{seed:frozen-compatibility}
 (\widehat B')^T\widehat\Lambda'
  =d E_0\Pi_0E=d\Pi_0.
\end{equation}

\subsection{Transport of an actual cluster monomial}

Fix a mutation word of length $s$ and a normalized cluster monomial
at its last seed. Let $E^{(j)}$ be the full mutation matrix from the
exponent lattice of seed $j+1$ to that of seed $j$, and put
$J_0=1$, $J_{j+1}=J_jE^{(j)}$. The map $J_j$ places
the exponent lattice of seed $j$ in the fixed initial lattice. Write
$\widehat B_j$ for its exchange matrix and set
\[
 \begin{aligned}
 \widehat\Lambda_j&=J_j^T\widehat\Lambda J_j,
 &\Omega_j&=J_j^T\Omega_0J_j,\\
 p_{j,i}&=-J_j\widehat b_{j,i},
 &C_j&=\{p_{j,i}:1\le i\le n\}.
 \end{aligned}
\]
Applying \eqref{seed:matrix-factorization} and
\eqref{seed:frozen-compatibility} successively in seed coordinates gives
$\widehat B_j^T\widehat\Lambda_j=d\Pi_0$ and makes $C_j$ a basis of
$\mathsf N$. Since $p_{j,i}\in\mathsf N$, \eqref{seed:radical} yields
\begin{equation}\label{seed:moving-pairings}
 \Omega_0(p_{j,i},J_ja)
 =d^{-1}\widehat\Lambda(p_{j,i},J_ja)
 =d^{-1}\widehat\Lambda_j(-\widehat b_{j,i},a)
 =-a_i.
\end{equation}
Thus the exchange and root-change calculations apply at every stage
with the current forms $\Omega_j$ and $\widehat\Lambda_j$.

Write the chosen cluster monomial in seed $j$ and transport its
monomial labels by $J_j$; call the result $P_j$. Each $P_j$ is an
actual finite based Laurent polynomial over $\Z[v^{\pm1}]$, by
Theorem~\ref{bz:laurent}. Equation~\eqref{seed:exchange-adjoint}
gives the rational identity
\begin{equation}\label{seed:actual-adjacent}
 P_j=\Ad(D_{p})P_{j+1},
 \qquad p\in C_j\text{ the root mutated at step }j.
\end{equation}
The two finite values are the all-negative initial values for the
respective wall systems. Lemma~\ref{seed:root-bimodule} and
Theorem~\ref{transport:mutation} thus identify their actual incoming
coefficients by a bijection of labels.

At the last seed, write the chosen normalized monomial as $M_s(a)$.
Then $P_s=X^{J_sa}$ and
$\Omega_0(p_{s,i},J_sa)=-a_i\le0$ by \eqref{seed:moving-pairings}.
Lemma~\ref{transport:singleton} therefore says that its incoming data consist
of a single coefficient equal to one. Applying the label bijections
backwards proves the same assertion for $P_0$. By
Theorem~\ref{wall:incoming-positive}, all coefficients of $P_0$ belong
to $\N((v^{-1}))$. They were already elements of
$\Z[v^{\pm1}]$; hence
\begin{equation}\label{seed:positive-intersection}
 \Z[v^{\pm1}]\cap\N((v^{-1}))=\N[v^{\pm1}]
\end{equation}
proves positivity in the central extension.

\subsection{Specialization and several components}

The actual initial Laurent torus has the homomorphism
\begin{equation}\label{seed:central-specialization}
 \operatorname{ev}_Y:
 \mathcal T_{\widehat\Lambda}\longrightarrow\mathcal T_{\Lambda},
 \qquad X^{(b,c)}\longmapsto X^b,
 \qquad Y_i\longmapsto1.
\end{equation}
It is a homomorphism because the added directions are in the radical
of $\widehat\Lambda$. Its application to a finite positive Laurent
polynomial preserves positivity.

Deletion of the auxiliary exchange rows commutes with matrix mutation.
If $E$ is the mutation matrix for the original current seed and
its form is $\Lambda$, the extended mutation matrix has the block form
\[
 \widehat E=\begin{pmatrix}E&0\\ R&I_n\end{pmatrix},\qquad
 \widehat E^T
 \begin{pmatrix}\Lambda&0\\0&0\end{pmatrix}\widehat E
 =\begin{pmatrix}E^T\Lambda E&0\\0&0\end{pmatrix},
\]
where $R$ is the $n\times m$ matrix with
$R_{ij}=\delta_{jk}[\widehat b_{m+i,k}]_+$. Thus at every seed the extended
form has the original form as its upper-left block and is zero on the
auxiliary directions.

We prove by induction that evaluation sends every extended cluster
variable to its original counterpart. Let $\widehat M$ and $M$ be
the current frames, with forms $\widehat\Lambda$ and $\Lambda$ in this
calculation, and write
$g_\pm=-e_k+[\pm\widehat b_k]_+$. Multiplying the extended exchange
relation on the right by $\widehat M(e_k)$ gives
\begin{equation}\label{seed:finite-exchange}
 \begin{split}
 \widehat M'(e_k)\widehat M(e_k)
 ={}&v^{\widehat\Lambda(g_+,e_k)}\widehat M([\widehat b_k]_+)\\
 &+v^{\widehat\Lambda(g_-,e_k)}\widehat M([-\widehat b_k]_+).
 \end{split}
\end{equation}
All factors lie in the finite Laurent algebra of the initial extended
seed. The right side uses nonnegative mutable powers and frozen units.
By the induction hypothesis and the block-form calculation, its
evaluation is the original exchange expression multiplied on the right
by $M(e_k)$. Hence
\[
 \operatorname{ev}_Y(\widehat M'(e_k))M(e_k)=M'(e_k)M(e_k).
\]
Right cancellation of the nonzero element $M(e_k)$ proves the induction.
The same block-form calculation preserves the centering factors, so
evaluation also sends every normalized cluster monomial to its
original counterpart.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If $n=0$, every cluster monomial is already an initial based monomial,
and the assertion is immediate. When the mutable compatibility
constants are equal, the preceding
argument proves the theorem. In general they are constant on each
mutable connected component by Lemma~\ref{bz:component-constants}. Fix one
component and hold the other mutable variables frozen. The preceding
proof applies to this smaller mutable set. A mutation in another
component changes neither its exchange columns nor the variables that
occur in its exchange relation. Its mutation matrix fixes the coordinate
vectors of all these variables, so their pairings and centering factors
are unchanged. Every cluster variable from this
component in an arbitrary mutation word is therefore the same rational
expression as the one obtained from the subsequence of mutations in
that component. All cluster variables are consequently positive in the
chosen initial seed. A normalized cluster monomial is a power of $v$
times an ordered product of these variables and frozen powers. Based
torus multiplication multiplies coefficients and introduces only powers
of $v$, so it preserves positivity. This proves the assertion for
monomials. Finally the initial seed was arbitrary, which proves the
assertion relative to every seed.
\end{proof}

\end{document}